\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=26mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{microtype,xcolor,booktabs,fancyhdr}
\definecolor{ink}{HTML}{12364A}
\definecolor{sea}{HTML}{00665B}
\definecolor{quiet}{HTML}{465C6A}
\usepackage[unicode,bookmarksnumbered,colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea]{hyperref}
\hypersetup{pdftitle={Forced probabilities and computability on faces of synchronous quantum correlations},pdfauthor={Ahmet Duman}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\qa}{\mathrm{qa}}
\newcommand{\qc}{\mathrm{qc}}
\newcommand{\qs}{\mathrm{qs}}
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{uniondisplay}{222A}
\pdfglyphtounicode{intersectiondisplay}{2229}
\pdfglyphtounicode{circleplusdisplay}{2295}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{uniontext}{222A}
\pdfglyphtounicode{intersectiontext}{2229}
\pdfglyphtounicode{circleplustext}{2295}
\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\hypersetup{pdfsubject={Version 2 of Hexagon 2612.04832}}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{Forced probabilities and computability}{maintitle}
\begin{center}
{\color{ink}\LARGE\bfseries Forced probabilities and computability\\[3pt] on faces of synchronous quantum correlations\par}
\vspace{8pt}
{\large Ahmet Duman\par}
\vspace{3pt}
{\small\color{quiet}Preprint \quad Version 2 \quad 20 December 2026\par}
\end{center}

\begin{abstract}
Which probabilities can be determined by the rules of a finite
game? With three answers, synchronous games force exactly the
limit-computable agreement probabilities at perfect play in
the closure of finite-dimensional correlations. With two answers
only zero and one are possible. Separately, we construct a fixed
exposed face of a binary correlation set. Varying a linear
objective on two joint probabilities realizes every ordered
triple in \([0,1]^3\) whose finite optimum is left-c.e., closure
optimum right-c.e.\ relative to the halting set and commuting
optimum right-c.e.\ Three nested planar projections have
respective Turing degrees \(0',0'',0'\). For a single objective,
passing from exact feasibility to arbitrarily small positive
tolerance changes the finite supremum, and even a halting oracle
cannot supply a rate of convergence to the new limit.
\end{abstract}

\section{A forced event and a constrained optimum}

Let \(K\) denote the halting set. Consider two distinct questions
\(x,y\) in a game whose best score is one. We will force the
following table at perfect play in the closure model, for
\(z=\sum_{e\in K}4^{-e-1}\).
\[
 \begin{array}{c|cc}
     & 1 & 0\\ \hline
   1 & z/2 &(1-z)/2\\
   0 &(1-z)/2&z/2
 \end{array}
 \qquad
 p(1,1\mid x,y)=z/2,\qquad
 \Pr[a=b\mid x,y]=z .
\]
Both questions have a third outcome of probability zero.
Either diagonal entry determines \(K\) given arbitrarily accurate
approximations. The score alone carries none of these digits.
We make no uniqueness claim for the full table.

A synchronous table assigns zero probability to unequal answers
at equal questions. Write \(C_q^s,C_{\qa}^s,C_{\qc}^s\) for the
synchronous parts of the finite tensor, closure of finite tensor
and commuting correlation sets. Theorems~\ref{thm:forced}
and~\ref{thm:sharpforced} characterize the values forced in each
model separately. A game forces a value only if some perfect
correlation exists and all perfect correlations in that model
give that value.
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Answers & Finite \(q\) & Closure \(\qa\) & Commuting \(\qc\)\\
\midrule
Three & Real algebraic & Limit computable & Computable\\
Two & \(0,1\) & \(0,1\) & \(0,1\)\\
\bottomrule
\end{tabular}
\end{center}
The game can depend on the target real. A limit-computable real
is the limit of a computable rational sequence, possibly with no
computable rate of convergence. If the game has a perfect finite
strategy, any agreement it forces in the closure must already be
algebraic. Indeed the perfect finite strategy is among the
closure witnesses and the finite classification applies.
The construction for the displayed example excludes even perfect
spatial strategies.

\clearpage
\paragraph{Which strategies are quantified over?}
Choi~\cite[Theorems 1--2]{choiforce} characterizes marginals
forced by perfect spatial strategies in finite rational games.
They are exactly the weakly computable reals, which admit a
computable rational approximation of bounded total variation.
The upper bound covers any forced answer event, including
agreement, even conditional on an event of positive probability
under every perfect spatial strategy. Requiring a perfect witness
of finite marginal entropy gives the computable reals.
The distinction is visible in our opening table. Its two marginals are fixed at \(1/2\), its agreement
carries the information, and the game has no perfect spatial
witness. Full synchrony makes the finite and spatial models
coincide here by~\cite[Theorem 3.10]{kps}.

\subsection*{One face for all triples}
We now change what is held fixed. The experiment, the equality
constraint and the two probabilities being read will all remain
the same. Only the coefficients of the objective vary.
For a common finite question set with two answers, write \(p\)
for the whole table.
For rational linear functionals \(L,H\) of the table, with
\(L\ge0\) on \(C_{\qc}^s\) and \(L=0\) somewhere on \(C_q^s\),
put
\[
  v_t(L,H)=\sup\{H(p):p\in C_t^s,\ L(p)=0\},
        \qquad t=q,\qa,\qc .
\]
The last two sets are compact. We impose the equality exactly in
all three cases. A left computably enumerable (left-c.e.) real
is the limit of a computable increasing sequence of rational
numbers, allowing repetitions. For right-c.e.\ use decreasing
sequences. Relativizing to
\(K\) allows membership queries to \(K\).

\begin{theorem}\label{thm:triples}
The possible triples of values in \([0,1]^3\) are precisely
\[
\begin{array}{ll}
    0\le \alpha\le\beta\le\gamma\le1,&
    \alpha\text{ left-c.e.},\\[-1pt]
    &\beta\text{ right-c.e.\ relative to }K,\\
    &\gamma\text{ right-c.e.},
\end{array}
\qquad
(\alpha,\beta,\gamma)=(v_q,v_{\qa},v_{\qc}).
\]
There is a fixed number of binary questions, a single rational
functional \(L\) exposing a proper face in each model and two
fixed rational linear statistics
\[
             D_i(p)=3p(1,1\mid x_i,x_0),\qquad i=1,2,
\]
for three distinct questions \(x_0,x_1,x_2\), such that
\[
                    H_s=512sD_1-256s^2D_2-255
\]
realizes every indicated triple as \(s\) runs over positive
rational numbers of the form \(2^{n+2}/3\), \(n\ge0\).
On the face, every question has marginal probability \(1/3\)
for answer one. Constants are interpreted as multiples of the
table normalization.
\end{theorem}

The coefficients of \(H_s\) grow without bound with \(n\).
The unit interval in the theorem bounds the prescribed optima.
It gives no uniform bound on the magnitude of \(H_s\) at
arbitrary tables. In particular the parameter \(s\) selects a
program by changing the objective, without changing the face.

A single rational optimization problem can therefore distinguish
the first and second Turing jumps. For a set \(D\) put
\(d(D)=\sum_{j\in D}4^{-j-1}\). Take
\[
       \alpha=d(K),\qquad
       \beta=2/3-d(K'),\qquad
       \gamma=1-d(K),
\]
where \(K'\) is the halting set for machines with oracle \(K\).
Use the usual codings with infinitely many halting and nonhalting
indices. These numbers are strictly ordered as required.
The real \(d(D)\) has exactly the degree of \(D\). Indeed after
subtracting earlier digits, the tail after digit \(j\) contributes
at most \(4^{-j-1}/3\), strictly below the contribution of digit
one at \(j\). Conversely one can bound the tail effectively given
the digits. Thus here the middle optimum has degree \(K'\),
while both others have degree \(K\). The first supremum cannot
be attained because any attained finite-dimensional optimum would
be real algebraic by quantifier elimination at that dimension.

Goldbring~\cite[Section 2, especially Proposition 2.4]{goldbring} discusses the uniform
left-c.e.\ and right-c.e.\ bounds on the tensor and commuting
values of nonlocal games. A failure of uniform computability
alone need not give any individual noncomputable real.
Here the constrained problem realizes specified individual
values and does so simultaneously in the three models.
A related real-valued classification appears in Douglas and
Mghirbi~\cite[Theorem 9.1(c) and Section 10]{dm}. They realize
the right-c.e.\ reals relative to \(K\) in the unit interval as
infima of critical moment exponents for the marginal states of
perfect spatial strategies. The middle value here optimizes a
linear function of probabilities in the closure of finite
correlations, jointly with two other optimization problems.

An unrestricted linear objective has identical suprema on a set
and on its closure. The conclusion of Theorem~\ref{thm:triples}
concerns one additional rational equality. It does not give an
unrestricted Bell inequality with a noncomputable quantum value.

Yang and Qian \cite[Theorems 8.1--8.2 and 8.5]{yq} project
Bell maximizing faces onto synchronous binary correlation sets
and lift a quadratic family to such a face. Here the optimizations
use one exposed face within the synchronous sets. The forced
event concerns a designated pair in every perfect correlation
of a particular game.

\paragraph{Sections and faces.}
Choi~\cite[Theorem A]{choisections} realizes nested convex
sets with specified effective descriptions simultaneously in
four models, by fixing rational entries of a binary experiment.
For example, put \([0,\alpha)\) in the finite and spatial models
when \(\alpha>0\), use \(\{0\}\) there when \(\alpha=0\),
and put \([0,\beta]\), \([0,\gamma]\) in the last two.
The finite-model section is an enumerable union of compact rational
intervals. The last two are effectively closed relative to \(K\)
and without an oracle, respectively. This application of Choi's
theorem already gives the triple of suprema on a coordinate
section, after decoding its rational scale. In
Theorem~\ref{thm:triples} the supporting equality is fixed
across all triples, the tables are synchronous, and all
marginals on the face are fixed. Even a single coordinate
section can encode all triples, as the following deduction shows.

\paragraph{A fixed section from Choi's theorem.}
Enumerate admissible triples \((\alpha_n,\beta_n,\gamma_n)\)
uniformly, allowing repetitions. To do so, start lower and upper
rational bounds at \(0,1\) and run arbitrary increasing and
decreasing candidates for the two outer values, ignoring updates
that cross or violate monotonicity. Both limits are computable
with \(K\). Clip a right-c.e.\ candidate relative to \(K\) to
the resulting interval, using the same monotonicity convention.
This gives the required middle value, uniformly right-c.e.\
relative to \(K\). Every valid triple has indices for which no
correction of its limits is needed.

With \(t_n=3/2^{n+2}\), send each height \(h\) in the four
intervals just described for index \(n\) to
\[
       \big(t_n,\ t_n^2(257-h)/256\big).
\]
Take the convex hull with the origin over all indices in each
model. The points lie in the unit ball. The finite and spatial
hulls are enumerable unions of compact rational polytopes.
The other two hulls are compact and effectively closed with
the required oracles. Indeed take finite prefixes of the segments
with decreasing rational upper bounds on heights and enclose
the remaining tail in a shrinking rational box about zero.
The resulting outer hulls converge to the intended hulls.
For \(s=1/t_n\) the functional \(512sx-256s^2y-255\)
returns \(h\) on segment \(n\). On any other segment \(j\)
it is at most \(1-256(1-st_j)^2<0\).
Choi's Theorem A now gives one calibrated section after rational
coordinate conversion. This argument does not supply the
supporting equality or full synchrony used here.

\paragraph{Further consequences in this version.}
Section~\ref{sec:resolution} compares the three planar images
of this face with Choi's geometric results~\cite[Theorem 2]{choicurve}.
Proposition~\ref{prop:triangles} encodes the three degrees in the
areas of triangles. Corollary~\ref{cor:slack} explains why
replacing exact equality by a small tolerance changes the answer.
Section~\ref{sec:face} also gives an exposing functional on the
full correlation sets. Finally Corollary~\ref{cor:marginals}
allows two single-question marginals to carry the entire family of
objectives on another face.

\paragraph{Relation to the companion.}
Sections 2--4 share text and proofs with the companion
paper~\cite{companion}, including the tracial model, the
halting-game construction, the instruction reader and the
conversion to affine projection equations. We give those
arguments here so that this paper can be read independently.
The numerical triple in its Appendix A is a special case of
Theorem~\ref{thm:triples} here. That appendix uses a direct
clock construction without the conditional tests. The fixed-face
classification and the conversion to a game forcing a designated
agreement are the subjects of the present paper. Neither uses
the companion's construction of a fully specified table.

\section{A common formulation by projections}\label{sec:models}

Two kinds of constraints will be kept separate. A game can
forbid an individual outcome pair. The exposed face will
instead impose a finite system of affine equations on projections
by making a sum of squared norms vanish. The distinction matters
in the closure model, where the limiting equations can be exact
even if no approximating finite table obeys them exactly.
Section~\ref{sec:gameconversion} converts such equations back
to forbidden pairs while preserving all the original pairings.

Let \(i=(x,a)\) index an outcome of a question. The following
operator formulation will be used throughout. For each question \(x\)
take projections \(F_{x,a}\) summing to \(I\), and set
\begin{equation}\label{eq:gamegram}
               P_{ij}=\tau(F_iF_j).
\end{equation}
Positivity and the sum constraint imply orthogonality within a
question. Indeed compression of \(\sum_{b\ne a}F_{x,b}=I-F_{x,a}\)
to \(F_{x,a}\) makes a sum of positive operators zero.

We may take the following algebras with faithful tracial states.
\begin{enumerate}
\item For \(q\), use a finite direct sum of matrix algebras.
\item For \(\qa\), use a tracial ultraproduct of such algebras.
\item For \(\qc\), use any unital \(C^*\)-algebra with a faithful trace.
\end{enumerate}
The equivalences for \(q\) and \(\qc\) follow from
Paulsen et al.\ \cite[Corollary 5.6]{psstw}. Quotienting by the
zero-trace ideal gives faithfulness. Kim, Paulsen and Schafhauser
\cite[Theorems 3.6 and 3.10]{kps} prove
\(C_{\qa}^s=\overline{C_q^s}\) and \(C_{\qs}^s=C_q^s\).
Here \(\qs\) allows the two tensor factors to be
infinite-dimensional.
We give the elementary ultraproduct details needed to use their
closure statement.

\begin{lemma}\label{lem:corners}
The above description of \(C_{\qa}^s\) is equivalent to
\(\overline{C_q^s}\). All three classes of algebras allow finite
direct sums with strictly positive probability weights and
compression to any nonzero projection with renormalized trace.
The same descriptions hold for correlations required to vanish
on any prescribed list of entries. In the closure case the zeros
are required in the limiting table.
\end{lemma}
\begin{proof}
Fix a free ultrafilter \(\mathcal U\) on the positive integers.
Given finite-dimensional algebras with faithful tracial states
\(\tau_l\), quotient the algebra of uniformly operator-norm-bounded
sequences by the closed two-sided ideal
\[
    \big\{(A_l):\lim_{\mathcal U}\tau_l(A_l^*A_l)=0\big\}.
\]
The ideal property follows by traciality and the operator norm
bound. The trace \(\lim_{\mathcal U}\tau_l\) on the quotient
is faithful. A convergent sequence from \(C_q^s\) gives
\eqref{eq:gamegram} there by taking the classes of the projections.

Conversely a projection in the quotient has projection lifts.
First take a self-adjoint lift \(A_l\). In each matrix algebra
replace \(A_l\) by its spectral projection for \([1/2,\infty)\).
The change in trace \(2\)-norm is at most \(2\|A_l^2-A_l\|_2\)
by the scalar inequality, so its ultralimit vanishes. For a whole
projective measurement, lift its projections successively in
the complements of the previous lifts, compressing a self-adjoint
representative to that complement before rounding. The last lift
is the remaining projection. This works independently for every
question. The resulting finite tables approach the required entries
along \(\mathcal U\), giving ordinary closure since the list is finite.

If a projection \(E\) has nonzero trace, its lifts \(E_l\) have
traces bounded away from zero on a set in \(\mathcal U\).
Ignoring the other indices, the corner \(E\mathcal A E\) is the
tracial ultraproduct of \(E_l\mathcal A_l E_l\) with traces divided
by \(\tau_l(E_l)\). Indeed the two null ideals agree there and
every corner element has a compressed lift. Finite weighted sums
are obtained by taking the same sums in each factor. The other
two classes admit these operations directly. All statements about
zeros now follow from the representations of the table itself.
\end{proof}

A game in this paper specifies \(n\) questions, \(m\) answers,
and a list \(\mathcal L\) of forbidden outcome pairs \((i,j)\).
Equal-question agreement is always required. A solution of type
\(t\in\{q,\qa,\qc\}\) is a family as in \eqref{eq:gamegram} in
the corresponding algebra satisfying
\[
                  F_iF_j=0\qquad ((i,j)\in\mathcal L).
\]
These equations are equivalent to zero probabilities, since
\(\tau(F_iF_j)=\tau((F_iF_j)^*F_iF_j)\).
Forbidden pairs may repeat or include \(i=j\).
If questions have different numbers of answers, pad unused
answers with a prohibition on pairing each with itself.
We assume \(n\ge1,\ m\ge2\).

\section{Upper bounds and game tests}
\paragraph{Upper bounds.}
For the membership tests, specify each input entry by a rational
number or by a nonzero integer polynomial and a rational interval
isolating one real root. These data allow exact real feasibility
tests even at equality.
At fixed total finite matrix dimension one may enumerate all block
sizes. Orthogonal projection equations, trace weights and specified
pairings are polynomial constraints on real and imaginary parts.
Real quantifier elimination decides feasibility. Enumerating the
dimension gives the \(\Sigma^0_1\) upper bound for \(q\).
By \cite[Theorem 3.6]{kps}, for \(\qa\) one asks for every
integer \(r\ge1\) whether some dimension realizes a synchronous
finite table within \(1/r\) of the specified table. This gives the \(\Pi^0_2\) bound.

For \(\qc\), test moment functionals on words of length at
most \(2r\) in the projection generators. Require the value one
on the identity, adjoint symmetry, traciality, modulus at most
one for every word, the prescribed pairings, and all projection
and partition relations multiplied on either side by words
whenever the degrees fit. Require the matrix of moments of
\(u^*v\) for words \(u,v\) of length at most \(r\) to be
positive semidefinite. Every such test is decidable by real
quantifier elimination. If all succeed, a diagonal subsequence
gives a positive tracial functional on all words satisfying the
relations. In the Hilbert space obtained by quotienting the
null vectors and completing, each generator acts by left
multiplication as a bounded projection. Indeed for a generator
\(F\) and polynomial \(a\),
\[
 \|Fa\|_2^2+\|(I-F)a\|_2^2=\|a\|_2^2 .
\]
The vector of the identity induces the required trace on the
generated \(C^*\)-algebra. This proves the \(\Pi^0_1\) upper
bound and compactness by the same diagonal argument.
For games in \(q\) and \(\qc\), impose only the forbidden zeros
in place of specified pairings. For \(\qa\), ask whether for each
integer \(r\ge1\) there is one synchronous finite table with \emph{all}
forbidden probabilities below \(1/r\). Necessity follows by
synchronous approximation. Conversely, a convergent subsequence
as \(r\to\infty\) gives the required zeros simultaneously in the
closure. The finite approximants may have positive losing probability.

It follows that \(v_q\) is left-c.e., by enumerating the rational
thresholds strictly exceeded in some finite dimension while
satisfying \(L=0\). Similarly \(v_{\qc}\) is right-c.e.
Apply the moment tests with \(L=0\) and \(H\ge r\) in place
of prescribed pairings. Some level fails exactly when the
rational number \(r\) is strictly above \(v_{\qc}\).

For the intermediate optimum, compactness gives
\begin{equation}\label{eq:penalty}
 v_{\qa}=\inf_{m\ge1}\ \sup_{p\in C_q^s}\big(H(p)-mL(p)\big).
\end{equation}
Indeed each inner supremum equals the maximum over \(C_{\qa}^s\)
by density. It is at least \(v_{\qa}\).
If \(|H|\le B\) on the table set, each maximizer \(p_m\)
satisfies \(0\le m L(p_m)\le 2B\). Thus any subsequential
limit as \(m\to\infty\) has \(L=0\). The limiting penalized value
is at most \(H\) at that limit point, which proves equality.
The inner suprema are uniformly left-c.e., hence uniformly
computable with oracle \(K\), by testing strict rational lower
bounds and bisecting. More explicitly, at stage \(j\) take the
least of rational upper approximations of accuracy \(2^{-j}\)
to the first \(j\) suprema, keeping the running minimum. These
numbers decrease to \(v_{\qa}\). The finite tables inside
\eqref{eq:penalty} may have \(L>0\) at every stage. Restricting
them to \(L=0\) would instead give \(v_q\) at every stage.

\paragraph{A conditional game.}
The reduction of Ji, Natarajan, Vidick, Wright and Yuen
\cite[Theorem 12.6]{jnvwy} constructs a finite game from
a machine run on empty input, with any data hardwired.
The finite question sampler and decision procedure run in bounded
time, so their tested pairs and losing answers can be listed
effectively by expanding all random choices. On halting it gives a
\emph{finite-dimensional} PCC strategy that wins with certainty.
On nonhalting even the supremum over finite-dimensional tensor
strategies without synchrony is at most
\(1/2\). To see the exact formulation needed here, use disjoint
copies of Alice's and Bob's questions in one list, keeping the
tested losing pairs across the copies. In a PCC strategy every
projector \(T\) on either list satisfies
\((T\otimes I)\psi=(I\otimes T)\psi\) on the shared vector, by
\cite[Definitions 5.8--5.11]{jnvwy}. Hence
\(\tau(D)=\langle\psi,(D\otimes I)\psi\rangle\) is a trace
on the algebra they generate. Indeed
\(\tau(TD)=\langle\psi,(D\otimes T)\psi\rangle=\tau(DT)\),
and cyclically moving single generators suffices.
The tested probabilities are \(\tau(F_i F_j)\). Quotienting
the trace null ideal yields a game solution. In the other
direction a solution of type \(q\) restricts on the two copies to a finite
tensor strategy by \cite[Corollary 5.6]{psstw}. This argument
does not require Alice's and Bob's original lists to coincide.
In particular on nonhalting there is no solution of type
\(\qa\), since finite strategies whose tested losing
probabilities converge to zero would have scores tending to one.

There exists a fixed game \(G_*\) solvable in class \(\qc\)
but not in \(\qa\). Otherwise any machine that did not halt
would have a game with no commuting solution. Dovetailing the
machine with the search for an infeasible moment test of its
game would decide halting. This argument uses only the two
directions of the preceding reduction. We may fix such a finite
game once and for all. There is also a direct specification.
Let \(G_e\) be the game just constructed for program \(e\)
run on input \(e\). Define program \(v\), on input \(e\),
to search for a failed commuting moment test of \(G_e\),
halting on success. Then \(v(v)\) cannot halt, since it
would give \(G_v\) both a failed test and a finite solution.
Thus every test passes, and the nonhalting gap excludes a
closure solution. We can use \(G_*=G_v\).

Given a machine, form the disjunction of its game with \(G_*\).
Use the disjunction game of Man{\v c}inska and Schmidt
\cite[Section 4 and Lemma 4.3]{disjunction}. We give the
tracial argument to cover all three classes.
For \(G\vee H\), use pairs \((x,y)\) of questions, one from
each game. An answer chooses a game by a tag and answers its
question. Forbid every pair of different tags, and for answers
with the same tag enforce that game's prohibitions. A solution
of either game suffices. Conversely, the projection obtained
by summing the outcomes of one tag is the same at every
question. Each such sum is orthogonal to the complementary
tag sum at every other question, giving both projection
inequalities. These common tag projections commute with all
the outcomes. Compress to a nonzero tag and fix the unused
question, invoking Lemma~\ref{lem:corners} to obtain a solution
of the selected game.

The resulting game always has a commuting solution. On halting
it has a finite solution, and on nonhalting it has no solution
in the closure. The reduction is effective with the one finite
choice of \(G_*\) hardwired. Compare Choi~\cite[Lemma 2,
Section 13]{choisections}, who encodes a graph to obtain the
same three solvability alternatives for a fixed system of
unitary equations with a varying scalar parameter.

\section{Encoding games and equations}
We work in the three classes of tracial algebras of
Section~\ref{sec:models}. Besides finite direct sums and nonzero
corners, each permits tensoring with a full matrix algebra with
its normalized trace. For the ultraproduct class this follows
entry by entry for a fixed matrix size, because the squared
tracial \(2\)-norm of a matrix is the sum of the squared
\(2\)-norms of its entries divided by the matrix size.

\subsection{Reading a game on a nonzero corner}

\begin{lemma}\label{lem:clock}
There is a fixed finite system of noncommutative polynomial
equations on projections, unitaries and positive contractions.
Its coefficients are affine over the rationals in \(\theta\).
From any game of Section~\ref{sec:models} one can produce a
rational parameter for which solvability of this system in
each class is equivalent to solvability of the game in
the same class.
\end{lemma}

\begin{proof}
Number the question--answer pairs \(0,\dots,L-1\), with
\(L=nm\). We seek projections \(F_i\) with each prescribed
question sum equal to the identity and each forbidden sum
\(F_i+F_j\) at most the identity. For projections this last
condition is equivalent to orthogonality, by compression to
the first projection. This includes \(i=j\).

\paragraph{A finite instruction string.}
An address and an accumulator both start at zero.
Use the following fixed set of digits.
\[
\begin{array}{cl}
 \toprule
 0 & \text{do nothing}\\
 1 & \text{increase the address by one}\\
 2 & \text{decrease the address by one}\\
 3 & \text{add the addressed projection to the accumulator}\\
 4 & \text{require the accumulator to be the identity, then clear it}\\
 5 & \text{clear the accumulator}\\
 6 & \text{end and restart}\\
 \bottomrule
\end{array}
\]
An addition of index \(i\) is the string \(1^i\,3\,2^i\).
For each question add its outcomes, then write \(4\).
For each forbidden pair add its two entries, then write \(5\).
End with a single \(6\). Every address lies in
\(\{0,\dots,L-1\}\). Requiring all partial sums to be positive
contractions imposes orthogonality within every group of
additions. The identity tests impose completeness.
The length is polynomial in the explicit game size.

Pad on the left with zeros. If the resulting digits are
\(d_0,\dots,d_{M-1}\), take
\[
               \theta=\sum_{t=0}^{M-1} d_t 16^{-t-1}.
\]
Choose enough padding for \(0<\theta<1/\max\{M,L\}\), which
takes at most logarithmically many extra digits since each zero
divides the value by sixteen. Every suffix code lies in
\([0,6/15]\). The bit cost is polynomial.

\paragraph{The fixed equations.}
Use unitaries \(U,V\), projections \(R,E,S\), and positive
contractions \(D,B,H,K,C,Z,A\). We use \(U\) for time,
\(V\) for changing addresses, \(R\) to start the string and
\(E\) to select the part of the address space on which the game
will be read. Impose
\begin{align}
 UV&=VU,\quad UE=EU,\quad VR=RV,\quad RE=ER,
      \quad SR=RS,\quad SE=ES, \label{eq:clockcomm}\\
 U^*DU&=D+\theta I-H,\quad H=RHR,\quad
 V^*BV=B+\theta I-K,\quad K=EKE .\label{eq:clockmass}
\end{align}
Use seven projections \(P_0,\ldots,P_6\) with sum \(I\), each
commuting with \(C\). Put \(J=\sum_{d=0}^6dP_d\). Require
\begin{equation}\label{eq:cursor}
     CR=\theta R,\quad 16 C-J=Z/2,\quad
     U^*CU=Z/2+\theta P_6,\quad AR=0 .
\end{equation}
For all seven digits impose the following equations
using multiplication on the right by \(P_d\).
\begin{align}
       U^* S U P_d &=
       \begin{cases}
          VSV^*P_d & d=1,\\
          V^*SVP_d & d=2,\\
          SP_d &\text{otherwise},
       \end{cases} \label{eq:address}\\
       U^* A U P_d &=
       \begin{cases}
          (A+ES)P_d & d=3,\\
          0 & d=4,5,6,\\
          AP_d &\text{otherwise},
       \end{cases}
       \qquad AP_4=EP_4 . \label{eq:acc}
\end{align}
No commutation of successive values of the addressed projection
is assumed.

\paragraph{Common-corner claim.}
Let \(X_t=U^{-t}XU^t\) and let \(i_t\) be the address just before
instruction \(d_t\). We claim that one projection \(Q=ER\) satisfies
\[
 \tau(Q)\ge\theta^2,\qquad [S_t,Q]=0,\qquad
 Q S_t Q=Q V^{i_t} S V^{-i_t} Q\qquad (0\le t<M).
\]
In particular every visit to an address reads the same projection
in the same corner.

Taking the trace in the second clock difference of
\eqref{eq:clockmass} gives \(\tau(E)\ge\tau(K)=\theta\).
Compressing the first to \(E\) and taking the trace cancels
the two terms involving \(D\), since \(UE=EU\). As
\(0\le H\le R\) and \(RE=ER\),
\[
 \tau(Q)=\tau(ERE)\ge\tau(EHE)=\theta\tau(E)\ge\theta^2>0 .
\]
This bound is for the given code. It needs no commutation
of \(H\) with \(E\).

Write \(c_t\) for the base-sixteen suffix starting at \(d_t\).
Inductively \(C_tR=c_tR\), starting with~\eqref{eq:cursor}.
On the range of \((P_d)_t\), which reduces \(C_t\), its spectrum
lies in \([d/16,(d+1/2)/16]\). These intervals are disjoint
and \(16c_t-d_t\in[0,6/15]\). Thus \((P_{d_t})_tR=R\).
The cursor update gives the next suffix on \(R\), with a restart
after the last digit.

Put \(\eta_t=1,-1,0\) for digits \(1,2\) and all others,
respectively. Right multiplication of the translated
\eqref{eq:address} by \(R\) removes the active digit projection.
Since \(V\) commutes with \(U,R\), we get
\[
 S_{t+1}R=V^{\eta_t}(S_tR)V^{-\eta_t},
 \qquad S_tR=V^{i_t}SV^{-i_t}R
\]
by induction from \(i_0=0\). The latter right side has range
in \(R\) by \(SR=RS\) and \(VR=RV\). Self-adjointness gives
\([S_t,R]=0\), and \(U,S\) both commute with \(E\). This
proves the claim without moving \(V\) past \(E\).

\paragraph{Extracting a solution.}
Every address is read. Denote the resulting projection by
\(F_i=QS_tQ\) at any visit to \(i\). Put \(A'_t=QA_tQ\).
We have \(A'_0=0\) by~\eqref{eq:cursor}. Removing the active
digit projection and compressing~\eqref{eq:acc} to \(Q\) gives
\[
 A'_{t+1}=
 \begin{cases}
 A'_t+F_{i_t} & d_t=3,\\
 0 & d_t=4,5,6,\\
 A'_t & \text{otherwise},
 \end{cases}
 \qquad A'_t=Q\ \text{if }d_t=4.
\]
Here \(QES_tQ=QS_tQ\). The inequalities \(0\le A'_t\le Q\)
survive compression even if \(A_t\) does not commute with \(Q\).
Just before a digit \(5\) they give \(F_i+F_j\le Q\), and
the test before a digit \(4\) gives the question sum \(Q\).
These are the game constraints in the corner with trace
\(\tau(\,\cdot\,)/\tau(Q)\), in the original class by
Lemma~\ref{lem:corners}.

\paragraph{Building a solution of the equations.}
Conversely take game projections \(F_i\) and adjoin matrix
registers of dimensions \(M,L\). Let \(U,V\) shift their
respective indices forward by one cyclically. Let \(R,E\)
select index zero in the respective registers. On the first
register use diagonal entries \(D[t]=((t-1)\bmod M)\theta\)
and \(H=M\theta R\). On the second use
\(B[j]=((j-1)\bmod L)\theta\) and \(K=L\theta E\).
These satisfy~\eqref{eq:clockmass} and are positive contractions
by padding. Take the time-diagonal cursor and digit projections
from the suffixes and the string, with \(Z[t]=2(16c_t-d_t)\).
The cursor equations hold, including at the last digit.

On the address register let \(S^{(0)}\) be block diagonal with
block \(F_{(-j)\bmod L}\) at \(j\). At time \(t\) with address
\(i\) take \(S\) to have block \(V^i S^{(0)}V^{-i}\).
Its block at address-register index zero is \(F_i\).
The accumulator \(A\) is the actual partial sum on that index
and zero on the others. The factor \(E\) in~\eqref{eq:acc}
is essential here. Updating at every index \(j\) would also
test the shifted list \(F_{(i-j)\bmod L}\), for which the game
constraints need not hold. Each partial sum at index zero is a positive
contraction by the game constraints. At the final digit the
address and accumulator are zero, giving the required cyclic
update. All equations now hold.
\end{proof}

\subsection{Affine equations on projections}

We use the graph and multiplication-triangle construction of
Douglas and Mghirbi~\cite[Section 4.2.1, equations (15)--(17)]{dm}.
For the related graph projection identities see Chen and
Zhao~\cite[Section 4, Lemmas 4.3 and 4.4]{cz}.
The proof here includes the support argument for our choice of
the two coefficients and keeps the parameter affine.

\begin{lemma}\label{lem:affine}
The system in Lemma~\ref{lem:clock} can be replaced, preserving
solvability separately in each of the three classes, by a fixed
finite list of affine equations on projections \(F_1,\ldots,F_s\)
of the form
\[
       B_g(F)=b_{g0}(\theta) I+\sum_{i=1}^s b_{gi}(\theta) F_i=0
\]
with rational affine coefficients. We can require
\(\sum_{i=0}^s |b_{gi}(\theta)|\le1\) throughout \([0,1]\).
\end{lemma}
\begin{proof}
First replace each projection by \((I+u)/2\) for a self-adjoint
unitary \(u\), and each positive contraction by
\((2I+u+u^*)/4\) for a unitary \(u\).
For the converse to the latter substitution, if \(X=2A-I\)
for a positive contraction \(A\), use
\(u=X+i(I-X^2)^{1/2}\). This is in the same algebra by
continuous functional calculus. Treat a unitary and its adjoint
as two unitary letters and impose that their product is the
identity. A self-adjoint letter has square one.
Expanding gives real linear combinations of unitary words,
with coefficients affine in \(\theta\). Use finitely many
symbols for the empty word \(1\), the letters and all required
products, recording multiplication constraints \(uv=w\).
This list is fixed.

\paragraph{A unitary as an off-diagonal block.}
Use three projections \(e_1,e_2,e_3\) summing to \(I\).
For every symbol \(u\) and \(i<j\) we construct a self-adjoint
variable \(T_{ij}(u)\), specified by affine combinations of
projections. Write \(E=e_i+e_j,\ D=e_i-e_j\). Introduce
projections \(P,W\) for this pair and symbol, requiring
\[
 T=T_{ij}(u)=2P-E,\qquad
                   (3T+4D)/5=2W-E .
\]
Both projections are supported on \(E\).
Indeed on a vector \(x\) in the complement in a faithful
representation we have \(Wx=(3/5)Px\). Taking the inner
product with \(x\) gives \(\|Wx\|^2=(3/5)\|Px\|^2\),
whereas taking squared norms gives the factor \(9/25\).
Thus both vanish on the complement and \(T^2=E\).
Squaring gives \(TD+DT=0\), hence the two diagonal blocks
of \(T\) are zero. Consequently \(T=X_{ij}(u)+X_{ij}(u)^*\)
where \(X_{ij}(u)=e_iTe_j\) satisfies
\[
        X_{ij}(u)X_{ij}(u)^*=e_i,\qquad
        X_{ij}(u)^*X_{ij}(u)=e_j .
\]
Conversely any such off-diagonal block yields the required
projections, since \(T\) and \((3T+4D)/5\) square to \(E\)
in that corner. In particular the three \(e_i\) are equivalent,
so none is zero.

\paragraph{Multiplication from one more projection.}
For three symbols \(u,v,w\), require
\begin{equation}\label{eq:triangle}
     \tfrac13\big(I+T_{12}(u)+T_{23}(v)+T_{13}(w)\big)
                       \quad\text{to be a projection}.
\end{equation}
This is an affine equality to a fresh projection variable.
Its \((1,3)\) block on squaring gives
\[
                       X_{12}(u)X_{23}(v)=X_{13}(w).
\]
Conversely this identity gives all the other blocks of
idempotence by the two partial isometry identities. First impose
\eqref{eq:triangle} for \((1,1,1)\). Put
\(J_1=e_1,\ J_2=X_{12}(1)^*,\ J_3=X_{13}(1)^*\).
Then \(J_i^*J_i=e_1,\ J_iJ_i^*=e_i\). Setting
\(\rho_{ij}(u)=J_i^*X_{ij}(u)J_j\) gives unitaries in the
first corner. The reference triangle gives
\(\rho_{ij}(1)=e_1\) for every pair. Inserting
\(J_2J_2^*=e_2\) into the product identity gives
\[
                  \rho_{12}(u)\rho_{23}(v)=\rho_{13}(w).
\]
Thus the triangles \((u,1,u),(1,u,u)\) identify all three
placements of \(u\). Denote their common value by \(U_u\).

\paragraph{An ordered word.}
Take the letters \(a,s,p\) for the time unitary and the signs
of \(S,P_1\), respectively. Expanding \(U^*SUP_1\) in
\eqref{eq:address} gives the word \(a^*sap\) with coefficient
\(1/4\). For each prefix of length at least two, append
its last letter to the preceding prefix by a triangle. The inverse triangle gives \(U_{a^*}=U_a^*\), so
the last triangle reads
\[
 J_1^*X_{13}(a^*sap)J_3
   =J_1^*X_{12}(a^*sa)J_2\,J_2^*X_{23}(p)J_3
   =U_a^*U_sU_aU_p .
\]
The two preceding triangles read \(a^*s\) and \(a^*sa\) in
that order. This same induction recovers every word without
permuting factors.

Finally impose each expanded real linear equation on the
\(T_{12}(u)\), using \(T_{12}(1)\) for the constant.
Taking its \((1,2)\) block and identifying the two corners
gives exactly that equation on the \(U_u\). The converse holds
because the coefficients are real. The first corner with
normalized trace thus supplies a solution of the original system.
Conversely a solution supplies all the blocks in its three-by-three
matrix amplification, by using \(U_u\) in block \((i,j)\)
and the adjoint in \((j,i)\). This proves both implications.

\paragraph{Uniform normalization.}
Collect coefficients in each affine row, including the constant
as index zero. For the raw row \(a_i+\theta c_i\) use
\[
   N=\sum_i\bigl(|a_i|+|a_i+c_i|\bigr),\qquad
   b_i(\theta)=(a_i+\theta c_i)/N .
\]
Discard only rows with \(N=0\), which vanish identically.
Otherwise \(N\) is a fixed positive rational. Convexity gives
\(\sum_i|b_i(\theta)|\le1\) throughout the interval. A row
vanishing at just one parameter retains its place in the list.
\end{proof}

\paragraph{Scope of the conversion.}
The proof of Lemma~\ref{lem:affine} applies to any finite list
of rational noncommutative polynomial equations in projections,
unitaries and positive contractions. Each expanded word uses
only finitely many prefixes, and the construction recovers
their products in order. For an inequality \(D\ge0\) on a
self-adjoint polynomial, take a positive rational norm bound
\(d\) from the coefficients and impose \(D=dP\) for a fresh
positive contraction \(P\). Its value \(D/d\) is then unique.
We can retain a named effect \((2I+u+u^*)/4\) by keeping its
letter and graph projections. Sections~\ref{sec:face}
and~\ref{sec:forced} recover its normalized trace using three
and four corners, respectively.

\section{Three target reals in a finite program}
\label{sec:program}

We prove the converse in Theorem~\ref{thm:triples}.
Fix admissible \(\alpha,\beta,\gamma\). Choose an ordinary
program producing dyadics
\[
       0\le a_i\uparrow\alpha,\qquad 1\ge c_i\downarrow\gamma .
\]
We may round increasing approximants down and decreasing ones
up to increasingly fine dyadic grids, preserving monotonicity.
\newtheorem{programlemma}{Lemma}
\renewcommand{\theprogramlemma}{\arabic{theorem}\alph{programlemma}}

\begin{programlemma}[Tests of the upper cut]\label{lem:uppercut}
From an index for a decreasing rational approximation to
\(\beta\) relative to \(K\), one obtains an ordinary computable
predicate \(P\) such that, for every dyadic \(r\in[0,1]\),
\begin{equation}\label{eq:uppercut}
               r>\beta
       \quad\Longleftrightarrow\quad
             \exists h\ \forall j\ P(r,h,j).
\end{equation}
Let \(N_{r,h}\) search for a \(j\) with \(\neg P(r,h,j)\),
halting upon success. Its conditional game has a commuting
solution for every \(r,h\). If \(r\le\beta\), all the games at
\(r\) have finite solutions. If \(r>\beta\), some game at \(r\)
has no closure solution.
\end{programlemma}
\begin{proof}
An oracle program accepts \(r\) when it first sees an approximant
strictly below \(r\). Let \(h\) encode a proposed finite accepting
run, with a yes or no answer for each oracle query and a finite
halting computation for each yes. Replay the run on \(r\), checking
the start, all transitions, queries, repeated answers, affirmative
witnesses and final acceptance. Reject malformed records and any
failed check by setting \(P(r,h,j)\) false for every \(j\).
For a valid record set it true exactly when no machine marked
no has halted within \(j\) steps. All these tests are finite.
A genuine accepting run gives a witness for every \(j\) with
the same \(h\). Conversely any incorrect negative answer is
exposed at a finite \(j\), so a record passing every check is
a genuine accepting run. This proves~\eqref{eq:uppercut}.
At equality no approximant is strictly below \(r\), so every
\(N_{r,h}\) halts, including those given malformed transcripts.
The assertions about games now follow from Section 3.
\end{proof}

Write \(\theta_{r,h}\) for the code of this conditional game
in Lemma~\ref{lem:clock}. It is a dyadic in \((0,1)\).
Producing it uses only the description of \(N_{r,h}\).
The procedure never waits for that machine to halt.

\subsection{Two deterministic computations}

A single integer \(n\) encodes the ordinary programs producing
\(a_i,c_i\) and the predicate of Lemma~\ref{lem:uppercut}.
Two fixed universal machines read this same integer. The decoder,
the enumeration of dyadics and transcripts, and the algorithm
producing game codes are fixed. Only valid descriptions for the
chosen targets are needed. We impose no decision procedure for
whether an arbitrary program has the claimed limits.

Machine A keeps a register \(S\) initially zero. Let \(s_t\) be
its value after \(t\) instructions, including the input phase.
Machine B keeps \(C\) initially one, and a threshold \(J\) and
game code \(T\) initially zero. Its test flag \(\Phi\) is the
projection for a designated control state. All numerical registers
are positive contractions. Here are the instructions that affect
the outputs. Registers retain their values between writes, and
each assignment to an output takes one step.

\begin{center}
\small
\begin{tabular}{@{}p{.25\linewidth}p{.695\linewidth}@{}}
\toprule
Instruction & Action \\
\midrule
Read input & Decode \(n\) in unary from \(\Theta\) as below.
Start the universal simulation with the indicated tape.\\
Prepare a dyadic & Clear a work register \(W\). For a value
below one, apply \(W\gets(W+d)/2\) for each bit \(d\), least
significant first. For one set \(W\gets 1\).\\
A, stage \(i\) & Compute \(a_i\), prepare it in \(W\), then
copy \(W\) to \(S\). Advance to the next stage.\\
B, stage \(i\) & Compute \(c_i\), prepare it and copy it to \(C\).
Take pair \((r,h)\) number \(i\). Prepare and copy \(r\) to
\(J\), then \(\theta_{r,h}\) to \(T\).\\
B, test & Enter the test state for one step with both registers
complete, then leave it and advance to the next stage.\\
Idle & Copy all registers with test flag off. This state has no
incoming transition from the computation.\\
\bottomrule
\end{tabular}
\end{center}

Thus \(s_t\uparrow\alpha\), \(C\) decreases to \(\gamma\),
and no partial output affects either bound. Every pair occurs
at a finite test time. Work on the tape between writes can take
arbitrarily many ordinary steps.

\paragraph{Reading the input.}
Use a common positive contraction \(\Theta\) commuting with all
variables in the construction. Write
\[
     z_n=\tfrac34\,2^{-n},\qquad
     I_n=\{\theta\in[0,1]:|\theta-z_n|<z_n/16\}.
\]
Each machine starts with \(W=\Theta\) on a blank tape. In an
input state, for \(W\le1/2\) it writes one unary mark, moves
one cell, and doubles \(W\). For \(W\ge2/3\) it exits the input
state and clears \(W\). Implement the choice by two orthogonal
projections adding to the input-state projection, with the two
inequalities imposed on the corresponding subspaces. The two
projections commute with the current registers. Other values
of \(W\) need not be accepted. Whenever the spectrum of
\(\Theta\) lies in \(I_n\), these instructions write exactly
\(n\) marks. Indeed the last value lies in
\((45/64,51/64)\), while every earlier one is below \(1/2\).
The rest of the computation is then independent of \(\Theta\).
On any subspace on which \(W\) is the appropriate multiple
of \(\Theta\), the inequalities force the same instruction.

\paragraph{Polynomial implementation.}
Within each machine the simultaneous control, tape and numerical
registers commute. This includes both sets of digit and remainder
variables and the input selectors. Represent the finite control by projections
summing to the identity. Use a two-sided tape and two stacks.
The right stack starts at the head, the left immediately to
its left. For alphabet digits \(1,\ldots,m\) and \(b>2m+1\)
integral, a stack code \(D_0\) is \(\sum_{i\ge1}d_i b^{-i}\).
Use the equations
\[
       bD_0=\sum_{j=1}^m j P_j+D'_0,\qquad
       \sum_{j=1}^m P_j=I,\qquad
       0\le D_0,D'_0\le I/2
\]
with \(P_j\) projections. The digit intervals are disjoint,
so a scalar code uniquely determines the top digit and the
remainder. The blank code is \(d_{\rm blank}/(b-1)\).
A pop gives \(D'_0\), and pushing \(d\) gives
\((dI+D_0)/b\). On a right move push the written digit onto
the left stack and pop the right. On a left move pop both
stacks, then push the written digit and the former left top
in that order onto the right remainder. A stationary move
only replaces the right top.

Thus for each control projection, stack code or numerical
register \(B\) the update \(F_B\) is a fixed rational polynomial.
Sum the instruction values multiplied by the products of their
control, input-branch and top-digit indicators, using an
indicator only where applicable. Temporary digit and branch
projections are recovered at each step by the stated relations.
Include an extra idle state, unreachable from the initial state,
that copies all registers and leaves the test flag off.
The idle configuration with blank tape then has a fixed point.
For example the coefficient for a right move from state \(q\)
reading digit \(j\) is the product of their two projections.
If the written digit is \(d\), multiply that coefficient by
\((dI+D_L)/b\) for the next left stack and by \(D_R'\) for
the next right stack, with \(D_L,D_R\) the current codes.
An input branch further multiplies the coefficient by its
selector. The control state for B's test gives \(\Phi\)
directly, so no independent choice of the flag is possible.
Use the slack contractions of Section 4 for inequalities.
Each slack \(D/d\) commutes with every variable commuting with
\(D\). A self-adjoint contraction is \(2P-I\) for a positive
contraction \(P\).

\subsection{A bounded counter}

Give each machine its own unitary \(U\), counter \(0\le D\le I\),
restart projection \(R\) and speed \(0\le X\le I\). Require
\(D,R,X\) to commute with one another and with all simultaneous
registers. Require \(X\) to commute with \(U\). The symbol \(X\)
here denotes the speed of the machine under discussion.
For \(B\) running over the updated registers impose
\begin{equation}\label{eq:machine}
  U^* D U=(D+X)(I-R),\qquad
  U^* B U=B_{\rm init}R+(I-R)F_B.
\end{equation}
Initial values include the input \(\Theta\). For machine A
require \(DR=R\). For machine B require \(DR\ge R/2\).
Use \(b_0=1\) and \(1/2\), respectively, for the restart
thresholds. No commutation across different times is required.

We give the verification on any nonzero subspace reducing the
machine and \(\Theta\), where \(\Theta\) has spectrum in \(I_n\)
and \(0<aI\le X\le bI\). The projection \(R\) cannot vanish,
since otherwise \(U^{-t}DU^t=D+tX\) contradicts boundedness.
Write \(B_t=U^{-t}BU^t\) for any variable.
Since \(X\) commutes with \(U\) and \(R\), it preserves
the initial subspace and \(X_t=X\).
On the initial \(R\) subspace, \(D_1 R=0\) and
\(B_1 R=B_{\rm init}R\). As long as
\(D_{t+1} R=tXR\) with \(tb<b_0\), the inequality
\(D_{t+1}R_{t+1}\ge b_0 R_{t+1}\) gives \(R_{t+1}R=0\).
Indeed \(D_{t+1}\) commutes with \(R_{t+1}\), and the initial
subspace is contained in its spectral subspace below \(b_0\).
The next update therefore advances the counter by \(X\) there
and executes one genuine instruction. At that time, each digit
projection reduces its stack code and confines the spectrum
of the scaled code to the corresponding digit interval. A known
scalar code on the initial subspace therefore selects the unique
digit there, even without commutation with the initial projection.
The code equation fixes the remainder. The two input selectors
commute with the current work register and have disjoint allowed
spectra, so the input inequalities select the branch in the same
way. All these inferences concern one time at a time. This proves by
induction that for \(tb<b_0\) the registers at time \(t+1\)
on \(R\) have their genuine values after \(t\) steps. It also
gives the next values, including the counter \((t+1)X\), even
if the next threshold is reached. Only restrictions to this
initial subspace have been used.

For scalar speed \(x>0\), a finite model through \(k\) steps
can be built whenever \(k x\in[b_0,1]\). On a time register
with positions \(0,\dots,k\) take the cyclic forward shift
\(U\), \(D[t]=t x\), and \(R\) selecting \(k\). Put the actual
registers through step \(k\) on the diagonal. The last update
is a restart and all equations hold.

\section{One system with three optima}
\label{sec:three}

Add a positive contraction \(Y\) commuting with all variables,
and make the speed \(X\) of machine A commute with all variables
as well. Write \(X_B\) for the speed of machine B. The two
machines' variables commute across machines. The value to be
measured on the intended input is \(\tau(Y)\).

The following notation separates the three uses of numbers
in the construction. All variables of the inner reader are fresh
copies, distinct from the variables in this table.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Symbols & Role \\
\midrule
\(\Theta,z_n,I_n\) & Central input, center and interval decoding program \(n\)\\
\(X,X_B\) & Speeds of A and B, respectively\\
\(S,C,Y\) & Output of A, upper bound from B and central value\\
\(\Phi,J,T,M\) & Test flag, threshold, inner game code and activation projection\\
\(Z_1,Z_2,V,\Delta_1,\Delta_2\) & Rotation coordinates, shift and two defects\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Three additional tests.}
For A require the terminal equality
\begin{equation}\label{eq:terminal}
                   YR_A=S R_A .
\end{equation}
Here and below subscripts A and B specify the machine when
needed. For B require
\begin{equation}\label{eq:values}
            Y\le C,\qquad 0\le M\le \Phi,\qquad
                         (Y-J)(\Phi-M)\le0 ,
\end{equation}
where \(M\) is a projection commuting with all simultaneous
registers of B, including the test flag \(\Phi\), and with its
counter, speed and restart. Thus when the flag is on, a test
can be skipped only on a subspace where \(Y\le J\).

Use one additional copy of the variables of
Lemma~\ref{lem:clock}. Require them to commute with \(M\) and
all simultaneous registers of B, including its counter, speed
and restart. Impose all equations of that lemma with parameter
\(T\) after multiplying by \(M\). In particular on the
\(M\) subspace the equations hold with the current parameter.
These variables and \(M\) need not commute with \(U_B\).
They may therefore take unrelated values at different test
steps. The new variables can be required to commute with those
of machine A. There are only finitely many of them.

\paragraph{A rotation of infinite order.}
Use commuting self-adjoint contractions \(Z_1,Z_2\) with
\(Z_1^2+Z_2^2=I\). They commute with every variable so far.
Add a unitary \(V\) required to commute with \(\Theta,Y,X\).
No commutation of \(V\) with the other variables is imposed.
Set
\begin{align*}
 \Delta_1&=V^*Z_1V-(3Z_1-4Z_2)/5,\\
 \Delta_2&=V^*Z_2V-(4Z_1+3Z_2)/5 ,
\end{align*}
and impose
\begin{equation}\label{eq:rotation}
              \Delta_1^2+\Delta_2^2\le X^2,\qquad
              X_B=(I+Z_1)/2 .
\end{equation}
These are rational polynomial constraints. In the proof write
\(Z=Z_1+iZ_2\) and \(\zeta=(3+4i)/5\). When \(X=0\) the
equations give \(V^* Z V=\zeta Z\) for a unitary \(Z\).
The number \(\zeta\) has infinite order because
\(\zeta+\bar\zeta=6/5\) is a nonintegral rational number and
hence cannot be an algebraic integer. Taking determinants shows
that exact rotation is impossible in positive finite dimension.
In any nonzero representation admitting exact rotation,
the spectrum of \(Z\) is the whole circle. It is nonempty,
closed and invariant under an irrational rotation, whose powers
are dense.

\subsection{Spectral restrictions}

We spell out which spectral cuts are legitimate in this argument.
Represent tracial algebras faithfully by left multiplication on
the Hilbert space completion for the trace \(2\)-norm.
For \(\qc\) we may take the weak closure in this representation.
The vector of the identity remains tracial by separate weak
continuity of multiplication. It is separating since its right
multiples are dense and right multiplication commutes with this
weak closure. Hence the extended trace is faithful.
For \(q\) all needed spectral projections already belong to the
finite algebra.

For \(\qa\) the unit ball of the tracial ultraproduct in
Lemma~\ref{lem:corners} is complete in the trace \(2\)-norm.
Here are details. Any contraction has contraction lifts by
applying the continuous singular-value cutoff
\(B\mapsto B\max(I,|B|)^{-1}\) to a lift, with
\(|B|=(B^*B)^{1/2}\). Given a Cauchy sequence, pass to a
subsequence with consecutive distances less than \(2^{-j}\)
for the step from \(j\) to \(j+1\). Choose lifts. There are
decreasing sets \(E_k\) in the ultrafilter on which the first
\(k\) lifted distances are at most \(2^{1-j}\), by finite
intersection. Intersect also with the indices at least \(k\).
At index \(l\) take the lift of term \(k+1\) for the largest
\(k\) with \(l\in E_k\), taking term one if necessary.
The triangle inequality on \(E_k\) proves convergence to the
class of this diagonal sequence. In particular the spectral
projections for intervals and singletons used below belong to
the same algebra. Approximate their indicators pointwise by
uniformly bounded continuous functions, and use dominated
convergence for the spectral measure. The trace \(2\)-norm
limit agrees with the strong limit in the trace representation
since on bounded sets \(2\)-norm convergence implies strong
convergence by testing first on the dense algebra.

All these projections commute with any variables commuting
with the relevant normal operator and its adjoint. Every
nonzero projection retains a model of the same type on its
corner, with renormalized trace. When a projection commutes
with only some variables, we restrict only those variables and
the relations involving them.

\begin{programlemma}[Activation]\label{lem:activation}
In class \(\qa\) or \(\qc\), let a nonzero projection in the
tracial algebra commute with every variable, including \(V\).
Work in its corner with the normalized trace. Suppose rotation
is exact there and B reads the intended program. This includes
a fixed initial tape with no input phase.
For any fixed finite step \(t\), the simultaneous registers of
B take their prescribed values at that step on a nonzero
subspace, after restricting the speed of B.
Suppose this step is an upper test with threshold \(r\) and
code \(\theta\), and \(Y\ge r'I\) throughout the initial corner for
some \(r'>r\). Then the game coded by \(\theta\) has a solution
in the same tracial class. The conclusion also applies to a lower
test with \(Y\le r'I\), \(r'<r\), when the skipping rule is
reversed.
\end{programlemma}

\begin{proof}
The assertion about register values
refers to completed outputs, tape, control and the instruction
values in the simulation, with the prescribed multiples of
\(\Theta\) allowed during input.

\emph{Choose a speed after fixing the time.}
Exact rotation gives the full circle as spectrum of \(Z\)
in the initial corner. Thus \(X_B\) has spectrum \([0,1]\).
Choose \(0<a<b<1\) with \(tb<1/2\).
The spectral projection of \(X_B\) for \([a,b]\) is nonzero,
since a nonzero continuous function supported in its interior
cannot vanish on the entire spectrum. Discard \(V\), the
rotation inequality and its slack before taking this speed
corner. The speed commutes with \(U_B\), the simultaneous
registers, \(D_B,R_B,Y,M\) and all reader variables.

\emph{Locate the prescribed step.}
In this corner \(R_B\ne0\) by~\eqref{eq:machine}. Its translate
\[
              P_t=U_B^{t+1}R_B U_B^{-(t+1)}
\]
is nonzero. The extra step is the restart itself. The induction
for~\eqref{eq:machine} gives the prescribed register values on
\(P_t\). At a test this yields
\[
 P_t\ \le\ D_*:=\Phi\,{\bf1}_{\{r\}}(J)
                         {\bf1}_{\{\theta\}}(T).
\]
Here \(\Phi\) denotes the relevant flag, also when upper and
lower tests have separate disjoint flags. The factors commute.

\emph{Pass to a reducing corner.}
The projection \(D_*\) commutes with \(M,Y,J\).
On an upper test the rule is \((Y-J)\Phi(I-M)\le0\).
In~\eqref{eq:values} this follows from \(M\le\Phi\), and with
two flags we impose the rule for the upper flag directly.
Multiplying by \(D_*\) gives
\[
 0\ \ge\ (Y-rI)D_*(I-M)
     \ \ge\ (r'-r)D_*(I-M)\ \ge\ 0 .
\]
For a lower flag the rule is \((J-Y)\Phi(I-M)\le0\).
Use \(rI-Y\) and the positive gap \(r-r'\) instead. Thus
\(D_*\le M\) in either strict case.
This proves
\[
          0\ne P_t\le D_*\le Q:=M\,{\bf1}_{\{\theta\}}(T).
\]
We use \(P_t\) only to witness nonvanishing.
The projection \(Q\) reduces all reader variables because they
commute with \(M,T\).
On \(Q\), activation is the identity and the code equals
\(\theta Q\). Hence all products in the reader equations
restrict to their products in the corner. Use
Lemma~\ref{lem:corners} to normalize the trace there, then
Lemma~\ref{lem:clock} to read the game in its own address corner
\(ER\). With respect to the normalized trace on \(Q\),
\(\tau_Q(ER)\ge\theta^2>0\). In the normalized trace of the
speed corner, \eqref{eq:machine} gives the further estimate
\[
 a\le\tau(X_B)=\tau((D_B+X_B)R_B)
      \le(1+b)\tau(P_t)\le(1+b)\tau(Q).
\]
Thus the game corner has trace at least \(a\theta^2/(1+b)\)
there. This bound may depend on the chosen test.
\end{proof}

\paragraph{A bound in the initial trace.}
In the exact-rotation corner of Lemma~\ref{lem:activation}, with
its normalized trace, the spectral law of \(Z\) is uniform on
the circle. Indeed \(\tau(Z^m)=\zeta^m\tau(Z^m)=0\) for every
nonzero integer \(m\), and trigonometric polynomials are dense.
Consequently \(X_B\) has density \(1/(\pi\sqrt{x(1-x)})\) on
\((0,1)\). For a strictly activated test at step \(t\), take
\(b=1/(2(t+1))\), \(0<a<b\), and write \(P\) for the speed cut
\([a,b]\). Before normalizing on \(P\), the restart identity gives
\[
 (1+b)\tau(PR_B)\ \ge\ \tau(PX_B)
 =\int_a^b\frac{x\,dx}{\pi\sqrt{x(1-x)}} .
\]
The transport preserves this trace since \(U_B\) commutes with
\(P\). The code corner contains the transported restart there.
The final reader corner therefore has trace at least
\(\theta^2\tau(PR_B)\) in the initial normalization. Taking
\(a=b/4\) and using \(1/\sqrt{1-x}\ge1\) gives the explicit bound
\[
  \frac{\theta^2}{1+b}\,\frac{2}{3\pi}(b^{3/2}-a^{3/2})
   \ \ge\ \frac{7\theta^2}{36\sqrt{2}\,\pi(t+1)^{3/2}} .
\]
This estimate is relative to the initial exact-rotation corner.
It provides no rate for approximate strategies.

\paragraph{A check on the transported restart.}
In fact \(P_t\) also reduces the reader under the stated
counter commutations. In the speed corner let
\(L_0=D_B X_B^{-1}\), \(E_j={\bf1}_{\{j\}}(L_0)\).
Then \(U_B^*L_0 U_B=(L_0+I)(I-R_B)\). By spectral calculus
\(U_B^*E_0 U_B=R_B\) and
\(U_B^*E_{j+1}U_B=E_j(I-R_B)=E_j\) for \(0\le j<t\), since
\(D_B\le jbI<I/2\) on \(E_j\). Hence \(P_t=E_t\).
Commutation with \(D_B,X_B\) now suffices. Using \(Q\)
above avoids relying on this additional observation.

The order of restrictions is summarized below.
\begin{center}
\small
\begin{tabular}{@{}p{.305\linewidth}p{.64\linewidth}@{}}
\toprule
Projection or subspace & Variables retained and purpose \\
\midrule
Central cuts in \(\Theta,X,Y\) & All variables, including \(V\).
On \(X=0\) the restricted rotation remains exact.\\
Speed \(aI\le X_B\le bI\) & B including \(U_B\), its registers,
\(Y,M\) and the reader. Rotation has already been used.\\
Transported restart \(P_t\) & Witness for the specified register
values. No restriction of the game equations to \(P_t\) is made.\\
Code corner \(Q\) & All inner reader variables. The time shift
\(U_B\) of the outer computation is no longer required.\\
Reader corner \(ER\) & Addressed projections and compressed
partial sums as in Lemma~\ref{lem:clock}.\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Upper bounds on the intended input}

Fix a closed subinterval of \(I_n\) and work on its nonzero
spectral projection for \(\Theta\). This reduces all variables.
Closed subintervals exhausting \(I_n\) then give the same
conclusions throughout that open interval.

\paragraph{The positive-speed part.}
First restrict to \(X>0\). Its spectral measure there is concentrated
on the numbers \(1/k\), \(k\ge1\). In fact if a closed interval
strictly inside \((1/k,1/(k-1))\) for \(k\ge2\) had nonzero
spectral projection, restrict to that interval. The verification
of~\eqref{eq:machine} on A gives the counter \(kX>I\) at
time \(k+1\) on its nonzero initial subspace, an impossibility.
A countable union of these closed intervals covers the positive
speeds other than the reciprocals.

On \(X=I/k\) the same verification gives \(D_{k+1}=I\)
and \(S_{k+1}=s_k I\) on that initial subspace. Restart is
forced there. Indeed the update gives
\((D_{k+1}+I/k)(I-R_{k+1})\le I\), so commutation of the
two factors excludes any part of the eigenvalue-one subspace
from \(I-R_{k+1}\). By~\eqref{eq:terminal}, \(Y=s_k I\)
on the initial subspace. This identity holds on the whole
\(X=I/k\) sector. Otherwise a nonzero spectral projection of
\(Y\) excluding \(s_k\) reduces all variables, and the same
argument on it gives a contradiction. Thus \(Y\le\alpha I\)
on \(X>0\). This proves the entire finite upper bound, since
\(X=0\) is excluded there by the determinant argument.

\paragraph{The zero-speed part.}
Centrality here is relative to the von Neumann algebra
generated by the variables. On \(X=0\) the rotation is exact.
If \(Y\le\gamma I\) failed,
first take a nonzero central part with \(Y\ge rI\) for some
\(r>\gamma\). Choose a step of B with completed output \(c_i<r\).
The first assertion of Lemma~\ref{lem:activation} forces this
output on a nonzero subspace, contradicting \(Y\le C\).
Together with \(\alpha\le\gamma\) this proves the commuting bound.

In class \(\qa\), if \(Y\le\beta I\) failed on \(X=0\),
choose dyadics \(\beta<r<r'\) and a nonzero central spectral part
\(Y\ge r'I\). Lemma~\ref{lem:uppercut} supplies an \(h\) for
which the game at \(r,h\) has no closure solution. Its test
occurs at a finite step. Lemma~\ref{lem:activation} on this part
would give a closure solution, a contradiction. This gives the
sharper bound since \(\alpha\le\beta\).

For example, with \(\beta=1/2\) one may use the predicate
\(P(r,h,j)=[r>1/2]\). At \(r=1/2\) every search halts immediately,
and \(Y=I/2\) permits skipping that test. At \(r=3/4\) no search
halts, so a nonzero part with \(Y\ge 7I/8\) would require a
game impossible in \(\qa\).

\subsection{Attaining the bounds}

Set \(\Theta=z_n I\). Choose integers \(N\) tending to infinity
with \(\delta_N=|1-\zeta^N|\to0\). They exist by pigeonholing
powers into successively shorter arcs and dividing two powers
in a common arc. No positive power equals one, so the exponents
cannot stay bounded. Put
\[
      z_j'=\zeta^j,\qquad
      x_j=(1+\operatorname{Re} z_j')/2>0,\qquad
      k_j=\lceil 1/(2x_j)\rceil ,
                  \qquad 0\le j<N .
\]
Every \(z_j'\) has rational real and imaginary coordinates and
none equals \(-1\), since \(\zeta\) has infinite order.
Use \(Z=z_j'I\) at site \(j\). There run the finite cyclic B
computation with speed \(x_j\) and last position \(k_j\).
It satisfies \(1/2\le k_jx_j\le1\). Indeed for \(x_j\ge1/2\)
there is one step, and otherwise \(k_jx_j<1/2+x_j\le1\).

Take \(Y=yI\) with \(0\le y\le\gamma\). All B computations satisfy
\(Y\le C\). Activate \(M\) exactly at test positions with
\(r<y\). For \(y\le\beta\) each activated game admits a finite
solution. A simple matrix summand suffices after the tracial
game equations have been imposed as identities. Using
Lemma~\ref{lem:clock} on each of the finitely many activated
positions, choose a common multiple of the corresponding matrix
dimensions for a game register and repeat the blocks there.
Use arbitrary variables of the correct types at inactive
positions. All game variables are diagonal in the site and
time indices. For \(y\le\gamma\) without the stronger bound
one can instead realize each activated game using the
\(G_*\) alternative, in a fixed tracial algebra for \(G_*\)
with finite matrix amplification. The same common multiple
then applies to the amplification sizes.

More explicitly, take \(d\) divisible by every required matrix
size on this grid, with \(d=1\) if none is required. Let \(m\)
be a common multiple of the \(k_j+1\). At site \(j\) repeat
the length \(k_j+1\) block \(m/(k_j+1)\) times. Every site
then uses \(M_m\otimes M_d\), tensored in the commuting
construction with the same tracial algebra for \(G_*\).
The choice of activated sites may depend on comparisons with
a noncomputable \(y\). This is a choice of witnesses. The
finite equations only express the skipping rule.
Combine the sites inside an additional \(M_N\) factor
and let \(V\) shift them cyclically by one place.
The scalar coordinates \(Z_1,Z_2\) on each site commute with
all site-diagonal variables, including \(U_B\). The shift \(V\)
commutes with the common scalars \(\Theta,Y,X\) used below.
It need not intertwine B or the reader across sites.
The error \(V^* Z V-\zeta Z\) vanishes except at the last
site, where it equals \((1-\zeta^N)I\).
Thus \(\Delta_1^2+\Delta_2^2\le\delta_N^2 I\).

\paragraph{Finite models.}
Choose any positive integer \(k\). Set \(X=I/k,\ y=s_k\).
Run the cyclic computation of A of length \(k+1\) on an
independent time register, so the terminal equality holds.
Use the finite construction of B since \(s_k\le\alpha\le\beta\).
For \(\delta_N\le1/k\) the rotation inequality holds too.
These are exact finite solutions with \(\tau(Y)=s_k\uparrow\alpha\).

\paragraph{The other two models.}
Use \(X=0\), and put A in its idle state with \(D_A=R_A=0\)
and \(U_A=I\). For \(y=\beta\) use the finite B construction,
and take a tracial ultraproduct as \(N\) tends to infinity.
All equations except exact rotation hold on each grid, and
the rotation errors tend to zero in operator norm. Equivalently
choose the rotation inequality slack to be zero, incurring error
\(\delta_N^2\). This gives a solution of type \(\qa\) with
\(Y=\beta I\). For \(y=\gamma\) do the same using the commuting
construction for B. The quotient by the trace \(2\)-norm null
ideal works equally for these tracial algebras and gives a
faithful tracial algebra of type \(\qc\). Hence \(Y=\gamma I\)
is attained there.

\section{One exposed face and a quadratic family}\label{sec:face}

The polynomial system just constructed is independent of the
targets. The two universal machines are fixed, and their input
is an internal register. Before converting to projections, add two positive contractions
\[
          W_i=\Theta^i(255I+Y)/256,\qquad i=1,2 .
\]
They exist because \(\Theta,Y\) commute. These definitions are
fixed rational polynomial equations. Apply the construction in
the proof of Lemma~\ref{lem:affine} to the enlarged system
without any scalar parameter. Use a binary question per
resulting projection variable. Denote the affirmative projections
by \(F_1,\ldots,F_d\) and put \(F_0=I\). Write the resulting
affine rows as \(B_g(F)=\sum_{i=0}^d b_{gi}F_i\) with
\(b_{gi}\in\mathbb Q\). Define \(P_{ij}=p(1,1\mid i,j)\)
for \(i,j>0\), using Alice's affirmative marginal for \(P_{i0}\),
Bob's for \(P_{0j}\), and \(P_{00}=1\). On a synchronous table,
\begin{equation}\label{eq:faceloss}
 L(p)=\sum_g\sum_{i,j=0}^d b_{gi}b_{gj}P_{ij}
     =\sum_g\tau(B_g(F)^*B_g(F))
     =\sum_g\|B_g(F)\|_2^2 .
\end{equation}
The first expression is rational and linear, using normalization
for constants. The last proves nonnegativity, and by
faithfulness its zero set imposes every row. This is a
proper face in each class. The all-no assignment violates the
three-corner partition, and we have constructed finite solutions.

All affirmative marginals on this face are \(1/3\).
Indeed the raw projections are the three equivalent corners,
the projections \(P,W\) used for off-diagonal blocks, and the
triangle projections. The first three have trace \(1/3\),
each off-diagonal term has trace zero by traciality, and
\(e_i-e_j\) has trace zero. The formulas in
Lemma~\ref{lem:affine} give the assertion for all remaining
projections.

Write \(W_i=(2I+u_i+u_i^*)/4\) in the original system.
Use the three distinct questions for the projections
\[
    P(u)=\tfrac12(E+T_{12}(u)),\qquad E=e_1+e_2,\qquad
                 u=1,u_1,u_2,
\]
calling them \(x_0,x_1,x_2\), respectively.
With \(\tau_1\) the normalized first-corner trace and
\(U_{u_i}\) the recovered unitary there, one has
\begin{align*}
 p(1,1\mid x_i,x_0)
   &=\tfrac14\big(\tfrac23+
            \tau(T_{12}(u_i)T_{12}(1))\big)\\
   &=\tfrac16\big(1+\operatorname{Re}\tau_1(U_{u_i})\big)
    =\tfrac13\tau_1(W_i).
\end{align*}
The middle equality follows by multiplying the two off-diagonal
blocks, since both diagonal terms use corners of trace \(1/3\).
Thus \(D_i\) in the statement is exactly the original
\(\tau(W_i)\) in both directions of the conversion.

For the chosen description \(n\), take \(s=1/z_n=2^{n+2}/3\).
The coefficients \(512s\) and \(-256s^2\) grow without bound in
magnitude. The unit interval in Theorem~\ref{thm:triples} concerns
the prescribed optima, with no such range imposed on individual
objective evaluations. Substituting \(W_1,W_2\) gives
\begin{equation}\label{eq:objective}
 H_s=\tau\big((I-(s\Theta-I)^2)(255I+Y)\big)-255 .
\end{equation}
Inside \(I_n\) the first factor is at most \(I\), so the
objective is bounded above by the corresponding upper bound for
\(Y\). Outside \(I_n\), the first factor is at most
\((255/256)I\) and the second is positive and at most \(256I\).
The two commute, so the objective is then nonpositive.
Spectral splitting is legitimate because \(\Theta\) commutes
with all original variables, and the trace averages the
normalized values of the two parts. At \(\Theta=z_n I\) we obtain \(H_s=\tau(Y)\).
The finite sequence tends to \(\alpha\) and the two limiting
constructions attain \(\beta,\gamma\), respectively. This proves
Theorem~\ref{thm:triples}.\nobreak\hfill\(\square\)

\paragraph{The same face without assuming synchrony.}
For an arbitrary binary correlation let \(L_{\rm cross}\)
be the first expression in~\eqref{eq:faceloss} and set
\[
 D(p)=\sum_{i=1}^d\Pr[a\ne b\mid i,i],\qquad
 L^\sharp=L_{\rm cross}+
 \left(1+\tfrac12\sum_g\sum_{i=1}^d b_{gi}^2\right)D .
\]
In all three models \(L^\sharp\ge D\), so its zero set is
precisely the same synchronous face. Indeed let \(A_i,C_i\)
be the players' affirmative effects on a common space with
state vector \(\psi\), and \(A_0=C_0=I\). Put
\(u_g=\sum_i b_{gi} A_i\psi\), \(v_g=\sum_i b_{gi}C_i\psi\).
Since \(A_i^2\le A_i\), \(C_i^2\le C_i\) and the two players'
effects commute, \(\|(A_i-C_i)\psi\|^2\le\Pr[a\ne b\mid i,i]\).
Polarization and Cauchy--Schwarz give
\[
 2L_{\rm cross}
 =\sum_g\big(\|u_g\|^2+\|v_g\|^2-\|u_g-v_g\|^2\big)
 \ge -D\sum_g\sum_{i=1}^d b_{gi}^2 .
\]
The inequality passes to the closure by continuity. On
synchronous tables \(L^\sharp=L\) by construction.

\section{Enforcing rational projection equations by perfect play}
\label{sec:gameconversion}

The previous construction uses affine equations on projections.
Douglas and Mghirbi impose rational rows on synchronized
projections in \cite[Theorem B]{dmB} and
\cite[Section 4.3, Lemma 4.3]{dm}.
We give a short variant for the three tracial classes. A
diagonal projection and one auxiliary support projection
enforce each row. This avoids a separate system of graph
isometries at this step. Original questions are retained,
so a specified joint probability can still be read directly.

\begin{lemma}\label{lem:gameconversion}
Let \(F_1,\ldots,F_m\) be projections subject to a finite list
of rational affine equations
\[
                 b_0 I+\sum_{i=1}^m b_i F_i=0.
\]
There is an effectively constructed finite synchronous game
with three answers and designated questions \(x_1,\ldots,x_m\)
such that, in each of the models \(q,\qa,\qc\), the set of
tables
\[
       \big(p(1,1\mid x_i,x_j)\big)_{i,j=1}^m
\]
among its perfect correlations is exactly the set of
\(\big(\tau(F_iF_j)\big)_{i,j=1}^m\) among solutions of the
equations in the corresponding tracial class. In particular
the same construction preserves existence and every original
one- and two-projection statistic simultaneously.
\end{lemma}

\begin{proof}
We work throughout with the faithful tracial descriptions.
The three-answer reduction below uses elementary refinements.
Harris \cite[Theorem 4.8 and Corollary 4.13]{harris}
gives a general three-answer reduction and affine
equivalences of winning correlation sets. Paddock and
Slofstra \cite{paddock} relate synchronous game algebras
to Boolean constraint systems. We implement the signed rows
directly and retain the named questions in the game.
Clearing denominators can require many repeated terms.
We assert effectiveness without a polynomial size bound.

\paragraph{Permitted operations.}
Represent every named projection by a question with outcomes
\(P,I-P,0\), forcing the third outcome to vanish by forbidding
its pairing with itself. A forbidden pair imposes orthogonality.
Containment \(P\le Q\) is orthogonality to \(I-Q\).
To impose containment in one outcome of a three-outcome
question, require orthogonality to both other outcomes.
Two containments identify any two specified outcomes.
This includes identifying the first outcome of a new question
with an existing outcome, so complements and the constants
zero and one are available.

To impose a disjoint sum \(P+Q=R\), use one three-outcome
question whose outcomes are identified with \(P,Q,I-R\).
A longer partition or disjoint sum is imposed by successive
partial sums along a binary tree. To impose commutation of
two projections \(P,Q\), introduce a partition
\(J_{00},J_{01},J_{10},J_{11}\) and require
\[
          P=J_{10}+J_{11},\qquad Q=J_{01}+J_{11}.
\]
It follows that \(PQ=QP=J_{11}\). Conversely commuting
projections supply this partition by their joint spectral
projections. Thus we can name products of commuting projections.
In terms of symmetries \(2P-I,2Q-I\) their product has positive
projection \(J_{00}+J_{11}\), so commuting products of signs
can be prescribed too. These operations use only questions
with three outcomes, orthogonality and synchrony. Taking a
rational distribution positive on all question pairs realizes
the finite list as a game. We retain separate questions for
the original \(F_i\).

One can require that matching answers on identical questions
always win, even when the answer is a padded zero. Replace
each forbidden self-pair of an outcome by forbidding that outcome
against every answer to a fresh dummy question in both orders.
The dummy can answer deterministically. Summing its outcomes
shows that the zero requirements are unchanged.

\paragraph{Auxiliary matrix units.}
Choose an integer \(k\ge1\) large enough as specified below.
We require \(k\) pairs of symmetries \(X_j,Z_j\), \(1\le j\le k\),
such that each pair anticommutes, different pairs commute
entrywise, and all these symmetries commute with the \(F_i\).
Commutation is already available. For anticommutation use a
Mermin--Peres magic square for each pair. We recall the
short exact argument, without a robustness assertion. See
also Coudron and Natarajan \cite{cn} for rigidity of the parallel game.

For one pair require a square of signs, with commutation within
each row and column, row products \(I\), and column products
\(I,I,-I\). Let its upper left two-by-two square be
\(\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\),
where \(b=X_j,\ c=Z_j\). The remaining entries must take the form
\[
        \begin{pmatrix}
              a&b&ab\\
              c&d&cd\\
              ac&bd&(ac)(bd)
        \end{pmatrix}.
\]
The last column forces \(abcd=-acbd\), so \(bc=-cb\).
Conversely take
\[
  X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
  Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix}
\]
as \(b,c\) on one two-dimensional factor and take another
copy \(a,d\) of \(X,Z\) on a separate factor. The two minus
signs from commuting \(a,d\) and \(b,c\) cancel in the last
row and column commutations, and the displayed square has
the required products. Independent factors implement all
squares by a finite matrix amplification.

In any solution put \(d_0=2^k\). For \(u\in\{0,1\}^k\) set
\[
 E_u=\prod_{j=1}^k\frac{I+(-1)^{u_j}Z_j}{2},
      \qquad X^u=\prod_{j=1}^k X_j^{u_j}.
\]
The \(E_u\) form a partition and \(X^u E_0 X^u=E_u\).
In a faithful representation on \(\mathcal H\), identify
\(\mathcal H\) with \(\mathbb C^{d_0}\otimes E_0\mathcal H\)
by sending \(|u\rangle\otimes v\) to \(X^u v\).
This is unitary since the ranges are precisely the orthogonal
summands \(E_u\mathcal H\). The \(X_j\) become bit flips,
and \(F_i=I\otimes f_i\) for \(f_i=F_i|_{E_0\mathcal H}\).
In fact \(X^u E_0 X^v\) are matrix units in the given algebra.
Each \(E_u\) has trace \(1/d_0\) by unitary conjugacy. Thus on
these matrix blocks the trace is the normalized matrix trace
times the normalized corner trace. To see this, move the
matrix units cyclically under the trace. Off-diagonal blocks
give zero and the diagonal copies of each corner element
give equal contributions.
Two joint spectral projections of the \(X_j\), formed by
the permitted operations, are
\[
 P_+=|+\rangle\langle+|\otimes I,\qquad
 P_-=|-\rangle\langle-|\otimes I,\qquad
 \begin{aligned}
  |+\rangle&=d_0^{-1/2}\sum_u |u\rangle,\\
  |-\rangle&=d_0^{-1/2}\sum_u(-1)^{u_1}|u\rangle .
 \end{aligned}
\]
Their sign patterns are all positive and negative only on
the first bit, respectively.

\paragraph{A signed sum as an orthogonality condition.}
Clear denominators in each equation. Write it as a sum of
positive terms minus a sum of negative terms, with repetitions
and with \(I\) allowed. Take \(2^{k-1}\) at least the largest
number of terms on either side in any equation. Pad each
side with zeros to this length. Assign the terms to the
indices \(u\), the positive terms to \(u_1=0\) and the negative
terms to \(u_1=1\). Write \(B_u\) for the unsigned assigned
projection, so the equation is
\[
                       \sum_u(-1)^{u_1} B_u=0.
\]
Name the projection
\[
                    D=\sum_u E_u B_u .
\]
Each summand is a commuting product and the sum is disjoint.
No commutation between different \(B_u\) is assumed.
Under the identification above, \(B_u=I\otimes b_u\) and
\[
              P_+ D P_-=
              \frac{|+\rangle\langle-|}{d_0}
                        \otimes\sum_u(-1)^{u_1} b_u .
\]
Consequently \(P_+ D P_-=0\) is equivalent to the original
equation on the whole space.

It remains to impose this three-factor zero. Use a fresh
projection \(G\) with
\[
                  P_-\le G,\qquad GP_+=0,\qquad GD=DG .
\]
These allowed relations give \(P_+DP_-=0\) immediately.
Conversely, when this product vanishes, take \(G\) to be
the support projection of
\[
               D P_- D+(I-D)P_-(I-D).
\]
This operator is positive and commutes with \(D\). Its support
is the closed linear span of the ranges of \(D P_-\) and
\((I-D)P_-\), so contains the range of \(P_-\). Both ranges
are orthogonal to that of \(P_+\) by \(P_+DP_-=P_+P_-=0\).
The support projection belongs to the same tracial model by
the spectral-cut argument above, taking the tracial weak
closure for \(\qc\) if necessary.

Use independent \(D,G\) for each equation with the same square
registers. From a perfect correlation we recover every affine
equation on the original projections. Conversely amplify a
solution by the indicated matrix factors with normalized trace,
and choose the support projections for all equations. This
does not change any original pairing. In detail, use a single
ancillary algebra \(M_d\) for the bit registers and the extra
magic-square factors of all rows. For every ordered pair \(i,j\),
\[
  (\operatorname{tr}_d\otimes\tau)
  \big((I_d\otimes F_i)(I_d\otimes F_j)\big)=\tau(F_iF_j).
\]
The choices of support projections require no further equations
between rows. The tracial game
description applies to exact zeros of the limiting table in
class \(\qa\), so this argument makes no assumption of exact
finite-dimensional approximants on the game face.
\end{proof}

\paragraph{A test that trace alone misses.}
Take the triples
\((1,2,2)\), \((1,-2,-2)\), \((-1,2,-2)\) and \((-1,-2,2)\).
For each triple set
\[
 F(a,b,c)=\frac16
 \begin{pmatrix}3+c&a-ib\\a+ib&3-c\end{pmatrix}.
\]
These four rank-one projections \(F_1,\ldots,F_4\) sum to \(2I\).
Indeed \(a^2+b^2+c^2=9\) gives determinant zero, and the three
coordinate sums vanish. No two are equal or complementary, so no
two commute. Take \(k=3\) and the eight blocks
\((F_1,F_2,F_3,F_4,I,I,0,0)\) of \(D\). In the register of the
proof let \(B=|-\rangle\otimes I\), \(J=[DB,\,(I-D)B]\).
Then \(B^*DB=I/2\) and \(J^*J=I_4/2\). The support used above
is \(G=2JJ^*\). It contains the range of \(B\), commutes with
\(D\) and is orthogonal to \(P_+\).
Replacing the first block by \(F_2\) preserves the trace of the
signed row but changes
\[
 P_+DP_- \quad\text{from }0\quad\text{to}\quad
 |+\rangle\langle-|\otimes(F_2-F_1)/8\ne0 .
\]
Thus this change precludes any admissible \(G\), even though
the scalar traces still balance.

\section{A finite game can force a noncomputable probability}
\label{sec:forced}

In this section a game has a deterministic predicate and a uniform
distribution on all ordered pairs of questions. It is synchronous,
so perfect correlations must agree at identical questions.
An \emph{agreement probability} at \(x,y\) is
\[
             A_{xy}(p)=\sum_a p(a,a\mid x,y).
\]
Say the game forces \(z\) in a model if it has a perfect correlation
there and every perfect correlation there has \(A_{xy}=z\)
for two designated distinct questions. A real is
\emph{limit computable} if it is the limit of a computable
sequence of rationals, with no prescribed convergence rate.

\begin{theorem}\label{thm:forced}
For finite synchronous games with at most three answers, the
agreement probabilities that can be forced in the closure
model \(\qa\) are exactly the limit computable reals in
\([0,1]\). Each such \(z\) can be forced by a game with
the following additional properties.
\begin{enumerate}
\item In every perfect \(\qa\) or \(\qc\) correlation, both
designated questions have fair binary marginals and the third
answer has probability zero. In every perfect \(\qa\)
correlation the joint probability of two yes answers is \(z/2\).
\item There is no perfect finite-dimensional or spatial strategy.
\item In the commuting model the agreement probabilities at
perfect play fill \([0,1]\), and the corresponding joint
yes--yes probabilities fill \([0,1/2]\).
\end{enumerate}
In particular one finite game of entangled value one has no
computable perfect correlation in the closure. A single joint
probability in every such correlation computes the halting set.
\end{theorem}

\begin{proof}
First suppose that the game forces \(z\) in \(\qa\).
For \(j=1,2,\ldots\), search for a finite-dimensional correlation
of score above \(1-2^{-j}\). The search terminates by the
definition of closure. It is effective by increasing the
dimension and using real quantifier elimination, refining the
agreement to within \(2^{-j}\) by rational intervals.
Every cluster point of the resulting correlations is perfect
in the closure. Thus the computed rational agreements converge
to \(z\). This direction does not need the three-answer bound.

\paragraph{Tests for a limiting value.}
Let \(d_j\to z\) be computable rationals in \([0,1]\).
We use the conditional game of Section 3 and the slow computations
of Sections~\ref{sec:program} and~\ref{sec:three}.
For each dyadic \(r\in[0,1]\), each positive integer \(h\)
and each positive integer \(l\), use two machines.
The upper machine searches for \(j\ge h\) with
\(d_j>r-2^{-l}\). The lower machine searches for \(j\ge h\)
with \(d_j<r+2^{-l}\). Consequently
\[
\begin{array}{ll}
 r>z &\Longleftrightarrow\ \text{some upper machine at }r
                         \text{ does not halt},\\
 r<z &\Longleftrightarrow\ \text{some lower machine at }r
                         \text{ does not halt}.
\end{array}
\]
For example, if \(r>z\), take \(2^{-l}<r-z\) and then a tail
on which \(d_j\le r-2^{-l}\). Conversely failure of that search
gives \(z\le r-2^{-l}\). Reversing the inequalities proves
the lower claim. At \(r=z\) both searches halt for every
\(h,l\), even if no term of the sequence equals \(z\).
Turn each machine into its conditional game. All these games
have commuting solutions. A halting machine permits a finite
solution and a nonhalting machine forbids a closure solution.

\paragraph{Enforcing both cuts.}
Use only machine B, with the program and initial tape fixed
to enumerate these tests one at a time. Omit machine A and the
input register, and impose exact rotation by setting \(X=0\)
in~\eqref{eq:rotation}. Keep \(Y\) central, \(0\le Y\le I\).
Omit the bound involving \(C\) in~\eqref{eq:values}.
At a test step let \(J\) be its threshold \(r\), let \(T\)
be the code of the corresponding conditional game and let
\(\Phi_+,\Phi_-\) be the disjoint upper and lower flags.
Replace the remaining activation tests by
\[
  M\le \Phi_++\Phi_-,\qquad
  (Y-J)\Phi_+(I-M)\le0,\qquad (J-Y)\Phi_-(I-M)\le0 .
\]
Keep the commutations of Section~\ref{sec:three}, with both
flags among the simultaneous registers. Each \(\Phi_\pm(I-M)\)
is a projection since \(M\) commutes with both flags. It is
the sum of the flags that bounds \(M\). Activation is required when
\(Y>r\) on an upper step or \(Y<r\) on a lower step. At
equality either test can be skipped. Each test occurs at a
finite step because writing its game code requires no knowledge
of halting.

There is no finite solution by exact rotation.
In any closure solution one has \(Y=zI\). To see the upper
inequality, if a nonzero central spectral part has \(Y\ge r'I\)
with \(r'>r>z\) and \(r\) dyadic, choose a nonhalting upper
machine at \(r\). Lemma~\ref{lem:activation}
forces its game in the same tracial class, a contradiction.
Here the two disjoint flags give the required upper and lower
skipping rules separately. For \(Y\le r'I\) on a nonzero
spectral part with \(r'<r<z\), the lower assertion of the
lemma applies to a nonhalting lower machine. In each case the
initial cut is a spectral projection of \(Y\), so it belongs
to the algebra and commutes with every variable including \(V\).
The exclusions give the claim, including when \(z\) is an endpoint.

With \(Y=zI\), activate just the upper tests at \(r<z\) and
the lower tests at \(r>z\). Every such search halts, so each
activated game has a finite solution. Use the grids of
Section~\ref{sec:three} with these choices. For arbitrary
\(Y=yI\), \(y\in[0,1]\), make the analogous strict comparisons
with \(y\) and use the fixed commuting alternative \(G_*\) for
each activated test. In both cases the grids satisfy all the
other equations but have rotation error \(\delta_N>0\).
Along the chosen sequence this error tends to zero. The tracial
ultraproducts therefore give exact solutions in \(\qa\) and
\(\qc\), respectively.

\paragraph{Reading the value without a rescaling.}
We give the details because the conclusion concerns a genuine
agreement event. In Lemma~\ref{lem:affine} use four corners
instead of three. Give every pair the same two projection
equations and use the identity and placement triangles on each
increasing triple \(i,j,k\), replacing \(I\) in the triangle
numerator by \(e_i+e_j+e_k\). Keep the word products on the
first triple. Equivalence of the corners gives trace \(1/4\)
for each. Using \(J_i=X_{1i}(1)^*\) for \(i>1\) identifies all
pairs by the identity triangles containing \(1\). The placement
triangles then give the same unitary on every pair, since the
triples share edges. The reverse construction uses four-by-four
amplification. Thus the argument of Lemma~\ref{lem:affine}
continues to hold.

Write \(Y=(2I+u+u^*)/4\) as in that lemma. For \(v=1,u\),
let \(P_{ij}(v)=(e_i+e_j+T_{ij}(v))/2\). Introduce two named
projections by the affine equations
\[
    F=P_{12}(1)+P_{34}(1),\qquad
    G=P_{12}(u)+P_{34}(u).
\]
The sums are disjoint. Each has trace \(1/2\).
On either pair the product of its two graph projections has
trace \((1+\operatorname{Re}\tau_1(U_u))/8\), where \(\tau_1\)
is the normalized first-corner trace. Hence
\[
   \tau(FG)=\tfrac12\tau_1(Y),\qquad
   \tau(FG)+\tau((I-F)(I-G))=\tau_1(Y).
\]
Apply Lemma~\ref{lem:gameconversion} and designate the questions
for \(F,G\). Retain their zero third outcomes, including
in the dummy-question convention of that lemma. Their pairings
are unchanged, so \(Y=zI\) gives precisely the two diagonal
entries \(z/2\) and the agreement \(z\) in \(\qa\).
In \(\qc\), \(Y=yI\) gives \(y/2\) in each diagonal cell
for every \(y\in[0,1]\). Fairness bounds each such cell by
\(1/2\). The equality \(C_{\qs}^s=C_q^s\) excludes spatial
perfection as well.

The game and designated pair are computable uniformly from
any program for a total convergent rational sequence \(d_j\)
with limit in \([0,1]\). Clip the terms to this interval
and include the program in B's finite description. The
construction needs neither the limit nor a convergence rate.

Finally choose \(z=\sum_{e\in K}4^{-e-1}\), approximating by
finite enumerations of the halting set \(K\). The single
yes--yes probability \(z/2\) computes \(K\) by the digit
separation in Section 1.
\end{proof}

\begin{corollary}\label{cor:modulus}
Suppose a finite synchronous game forces \(z\) at \(x,y\) in
\(\qa\). An \emph{agreement modulus} is a function
\(m:\mathbb N_{>0}\to\mathbb N_{>0}\) such that, for every
finite-dimensional strategy \(p\),
\[
 \operatorname{score}(p)>1-2^{-m(n)}
       \quad\Longrightarrow\quad |A_{xy}(p)-z|<2^{-n}.
\]
An oracle for \(K\) computes such a modulus uniformly from
the game and the pair, without being given \(z\).
Conversely every modulus computes \(z\). For the game with
\(z=\sum_{e\in K}4^{-e-1}\), the least Turing degree of a
modulus is therefore exactly that of \(K\). All assertions
hold both for unrestricted finite strategies and when only
synchronous finite strategies are tested.
\end{corollary}
\begin{proof}
Fix either strategy class. For positive integers \(k,n\) ask
whether two strategies in the class both score above
\(1-2^{-k}\) and have agreements differing by more than
\(2^{-n-1}\). A positive answer is computably enumerable.
Enumerate pairs of local dimensions and test the two finite
systems jointly by real quantifier elimination, imposing
synchrony only in the restricted case. The oracle \(K\) can
therefore decide the question. Search for the first \(k\)
giving a negative answer. If none existed, a convergent
subsequence of pairs of tables as \(k\to\infty\) would yield
two perfect closure correlations separated in agreement by
at least \(2^{-n-1}\), contradicting the hypothesis.

Take this \(k\) as \(m(n)\). At every strict score threshold
below one there are finite strategies approaching a perfect
closure table. This is the definition of closure in the
unrestricted case and follows from Kim, Paulsen and
Schafhauser~\cite[Theorem 3.6]{kps} in the synchronous case.
Comparing any qualifying strategy with that sequence gives
distance at most \(2^{-n-1}\) from \(z\).

Conversely, with any modulus as oracle, find a finite strategy
of score above \(1-2^{-m(n+1)}\) and localize its agreement
within \(2^{-n-1}\) by real feasibility. The resulting rational
is within \(2^{-n}\) of \(z\). The digit separation in Section 1
then gives the lower bound for the specified game.
\end{proof}

Thus every sequence of finite strategies with scores tending
to one has agreements tending to \(z\). For the specified game
there is no computable rate in terms of score loss, even though
the optimal score itself is the computable number one. The
result supplies no procedure for recovering the halting set
from finite experimental data.

\begin{theorem}\label{thm:sharpforced}
For three answers, the analogous forced values in \(q\) (or
\(\qs\)) are exactly the real algebraic numbers in \([0,1]\).
In \(\qc\) they are exactly the computable reals in \([0,1]\).

For a synchronous two-answer game fix an ordered pair of distinct
questions.
In each of \(q,\qs,\qa,\qc\) the set of joint tables on that
pair at perfect play is the convex hull of the tables on that
pair from perfect deterministic assignments. Thus the agreement
range is the same in all four models and is one of
\(\varnothing,\{0\},\{1\},[0,1]\).
\end{theorem}
\begin{proof}
If a finite model exists, fix any dimension in which it exists.
The projection of the real polynomial feasibility set to the
agreement coordinate is a singleton, so its element is real
algebraic. The spatial case follows by synchrony. Conversely,
specify the real algebraic number by a rational polynomial and
a closed rational isolating interval. Impose the polynomial
equation and interval bounds on a positive contraction \(Y\).
The spectral theorem forces that scalar and it has a
one-dimensional realization. The four-corner construction and
Lemma~\ref{lem:gameconversion} give the stated game.

Choi~\cite[pp.~18--19]{choiforce} gives the commuting
computability bound for a forced probability by taking outer
extrema over truncated moments of both players' effects.
Here the same argument applies to agreement using the tracial
moment sets of Section 3 with the forbidden zeros. The
intervals from minimum to maximum agreement at
each level are nested, with computable algebraic endpoints
by compact semialgebraic optimization. Their lengths go to
zero if agreement is forced. Otherwise a subsequence of
each sequence of extremizers gives two different agreements
in the limit by the diagonal argument. Waiting for length
less than a requested positive tolerance therefore computes
the forced real.

Conversely, given a computable \(z\in[0,1]\), run B alone
with exact rotation and without conditional games.
At each successive completed output enforce
\(l_j I\le Y\le u_j I\), using registers that initially
hold zero and one and are replaced by dyadic bounds
\(l_j\le z\le u_j\) of length at most \(2^{-j}\).
The game and designated pair are computable uniformly from
a program returning rationals \(q_n\) with \(|q_n-z|\le2^{-n}\).
At stage \(j\), clip \(q_{j+2}\pm2^{-j-2}\) to \([0,1]\) and round
the endpoints outwards to multiples of \(2^{-j-2}\).
Each completed bound persists until replaced.
On a central spectral part separated from \(z\), choose a
completed bound excluding that part and then restrict to
positive speeds small enough to force that step before restart
by the first assertion of Lemma~\ref{lem:activation}. The
nonzero subspace at that step contradicts the bound. The rotation
grids with \(Y=zI\) yield a closure solution, hence a commuting solution.
The same readout completes the construction.

\paragraph{One pair with two answers.}
For existence of a perfect deterministic strategy in binary
games see \cite[Theorem 3]{chtw} and \cite[Proposition 3.3]{yz}.
Here synchrony lets us prescribe any one positive cell as well.

Take a perfect commuting correlation \(p\) and use the faithful
tracial representation~\eqref{eq:gamegram}. Regard the two events
of a question as complementary literals \(l,\bar l\), with
\(F_{\bar l}=I-F_l\). Use \emph{all} zero cells of \(p\), which
include every prohibition of the game. A zero for \(l,m\)
gives \(F_lF_m=0\) by faithfulness, hence the implications
\(l\to\bar m\), \(m\to\bar l\), interpreted as inclusions of
projection ranges. A Hardy pattern would require a positive
cell \(l,m\) together with implications \(l\to r\), \(m\to s\)
and a zero for \(r,s\). The inclusions rule this out. Thus the
extension of any positive cell to a deterministic assignment
avoiding all zeros also follows from the binary support criterion
of Mansfield and Fritz \cite[Proposition 4]{mf}, since \(p\)
is nonsignalling. We give a direct proof.

In the implication graph every path has its contrapositive.
No strongly connected component contains complementary literals,
as their projections would be equal. Fix a positive cell \(l,m\)
and let \(D\) consist of all literals reachable from \(l\) or
\(m\), including those two. If \(r,\bar r\in D\), some
\(i,j\in\{l,m\}\) satisfy \(F_i\le F_r\), \(F_j\le I-F_r\).
Then \(F_iF_j=0\), contradicting positivity of the chosen cell,
even if \(i=j\) since then \(F_i=0\).

Set \(D\) true and its complements false. No edge leaves \(D\),
and no unassigned literal implies a false one by contraposition.
Complementation pairs the remaining components. Order them
topologically and set a literal true when its component is later
than its complement's. A true \(i\) implying a false \(j\)
among these components would give
\([i]\le[j]<[\bar j]\le[\bar i]<[i]\).
Thus the assignment respects every implication, avoids every
zero of \(p\), and realizes the chosen cell.

Choose such an assignment for each positive cell on the fixed
pair and mix them with the corresponding cell probabilities.
This matches all four entries there. Conversely each mixture
is finite dimensional by direct sums. This proves the table
claim, including the empty case. The agreement ranges follow
by taking the convex hull of the deterministic agreements.
Each singleton is enforced by forbidding the opposite event.
\end{proof}

\begin{samepage}
The restriction to one pair matters. In the game asking only
for synchrony on three questions, use normalized matrix trace
and let the yes projections be onto the lines spanned by
\((1,0),(1,2),(1,-2)\) in \(\mathbb C^2\). The agreements are
the squared normalized overlaps \(1/5,1/5,9/25\), whose sum is
\(19/25\). Every deterministic binary assignment agrees on at
least one pair, so no mixture matches all three.
\par\end{samepage}

\section{What can be recovered from two probabilities?}\label{sec:resolution}

Write \(F_t=\{p\in C_t^s:L(p)=0\}\) for the fixed faces of
Theorem~\ref{thm:triples}. Keep only the two entries specified
there, in the scale \(\pi(p)=(D_1(p),D_2(p))\). This produces three
compact convex subsets of the same unit square,
\[
 P_q=\overline{\pi(F_q)},\qquad
 P_{\qa}=\pi(F_{\qa}),\qquad P_{\qc}=\pi(F_{\qc}).
\]
The first closure is important. A finite strategy contributing to
\(P_q\) must satisfy the equality before taking any limit.

Choi~\cite[Theorem 2]{choicurve} states a degree \(K'\) result
for a planar coordinate section of \(C_{\qa}\) and, on a second
section, for its area and perimeter separately. The graph
hardness input in \cite[Lemma 2]{choicurve} invokes Mousavi,
Nezhadi and Yuen \cite[Lemma 6.7]{mny}. We do not use that graph
reduction or its compression argument. We project a face,
allowing all undisplayed entries to vary subject to the face
constraint. We can compare three models in the very same plane.

Say that an oracle computes a compact convex set if it outputs,
on input \(j\), a rational polygon within Hausdorff distance
\(2^{-j}\). For a real number use rational approximations of
the same accuracy. We specify degrees by the least oracle power
sufficient, up to Turing equivalence. Write \(\oplus\) for joint
access to two oracles.

\begin{theorem}\label{thm:plane}
The three bodies have nonempty interior and satisfy
\(P_q\subsetneq P_{\qa}\subsetneq P_{\qc}\). Their degrees are
\[
       P_q\equiv_T K,\qquad P_{\qa}\equiv_T K',
       \qquad P_{\qc}\equiv_T K .
\]
Let \(a_t\) denote either area or perimeter, with the same choice
in each model. Then
\[
       a_q\equiv_T K,\qquad K\oplus a_{\qa}\equiv_T K',
       \qquad a_{\qc}\equiv_T K .
\]
Two real linear statistics are minimal for realizing all the
triples in Theorem~\ref{thm:triples} by varying an affine objective
on fixed feasible sets.
\end{theorem}

\begin{proof}
For a compact convex set \(P\) put
\(h_P(u)=\max_{x\in P}u\cdot x\).
The support values in direction \((512s,-256s^2)\), less \(255\),
give exactly the three optima. The strictly ordered example
\((d(K),2/3-d(K'),1-d(K))\) in Section~1 proves both strict
inclusions and all the set lower bounds. A single fixed rational
direction suffices, since a Hausdorff error \(\epsilon\) changes
its support value by at most \(\|u\|\epsilon\).

In fact \(P_q\) cannot be a polygon, even a degenerate one.
Infinitely many different triples require an unbounded sequence
of \(s\)'s with the first optimum in \([0,1]\). Some vertex
\((x,y)\) of a putative polygon would maximize along an unbounded
subsequence. Yet \(512sx-256s^2y-255\) there either diverges or
is identically \(-255\). This proves the interior assertion by
convexity. For minimality, on one real coordinate an affine objective
uses either the three upper endpoints or the three lower endpoints.
Whenever \(\gamma>\alpha\), the ratio
\((\beta-\alpha)/(\gamma-\alpha)\) therefore takes at most two
values. The triples \((0,r,1)\) with \(r\) rational in \([0,1]\)
already rule this out.

\paragraph{Approximating the bodies.}
Uniformly in rational \(u\), Section~3 gives left-c.e.\ support
for \(P_q\), right-c.e.\ support relative to \(K\) for \(P_{\qa}\)
by~\eqref{eq:penalty}, and right-c.e.\ support for \(P_{\qc}\).
In each case one further jump computes the support to prescribed
accuracy. To recover a polygon, take a rational \(\epsilon\)-net of
unit directions and intersect the square with the corresponding
support half-planes, rounding each bound upwards with error at most
\(\epsilon\). Such nets can be found by rational parametrization
of the circle and a finite covering test. For each point outside
\(P\) in the polygon, take the direction from its nearest point
in \(P\) to that point. The support inequality in a net direction
within \(\epsilon\) bounds its distance by
\((1+\sqrt2)\epsilon\), since the diameter of the square is
\(\sqrt2\). This proves the set upper bounds.

\paragraph{Recovering shape from a single number.}
First obtain one-sided polygon approximations with no rate.
For \(q\), enumerate real algebraic finite solutions of the
projection and trace equations and take successive convex hulls
of their images. These images are dense in \(P_q\), since every
open rational box meeting \(\pi(F_q)\) has a witness over the
real algebraic numbers by quantifier elimination. For \(\qc\)
and \(\qa\), intersect the square successively with all enumerated
strict rational upper bounds on rational supports, using closed
half-planes. Only the \(\qa\) enumeration uses \(K\).
Separation gives the desired intersection. Compactness gives
Hausdorff convergence in all three cases. Discard the initial
inner polygons up to the first with interior, and fix a disk of
rational radius \(r>0\) in that polygon. Every subsequent
approximation and all three bodies contain this disk.

Here are explicit error bounds. For nested convex bodies
\(P\subseteq Q\) in the square containing that disk, let
\(\delta=d_H(P,Q)>0\). Choose \(x\in Q\) at distance \(\delta\)
from \(P\). Contracting the disk towards \(x\) by the factor
\(\delta/3\) gives a disk in \(Q\) disjoint from \(P\). Hence
\[
 \operatorname{area}(Q)-\operatorname{area}(P)
 \ge \pi r^2\delta^2/9,\qquad
 \operatorname{per}(Q)-\operatorname{per}(P)
 \ge \delta^2/(4\sqrt2).
\]
For the second inequality, \(h_Q-h_P\) is nonnegative, attains
\(\delta\) in the nearest-point direction and is
\(2\sqrt2\)-Lipschitz in angle. It is at least \(\delta/2\)
on an arc of length \(\delta/(2\sqrt2)\). By Cauchy's perimeter
formula its integral over the circle is the perimeter difference.
Indeed for polygons the sum of absolute edge projections is twice
the width. Integrating over a half-circle gives the formula,
which passes to convex bodies by inscribed polygon approximation.

Conversely the perimeter difference is at most \(2\pi\delta\).
For area, dilating \(P\) by \(1+\delta/r\) about the disk centre
covers \(P+\delta B\supseteq Q\), where \(B\) is the unit disk.
This bounds the area difference by \((1+\delta/r)^2-1\).
Thus the effective outer approximations above compute both scalars.
In the reverse direction use the chosen scalar to stop the
one-sided sequence when the corresponding gap is strictly below
the displayed lower bound for the requested error. Dovetail
strict comparisons so equality cannot stall the search. This
recovers the body. For algebraic vertices, reserve half the
allowed error for rounding each vertex to rational coordinates
and take the hull again. The middle sequence uses the additional oracle \(K\).
The argument leaves open whether \(a_{\qa}\)
alone computes \(K'\) for this projection.
\end{proof}

\subsection*{A second pair for which the area alone suffices}

There is a simple way to remove the auxiliary oracle in the
middle scalar lower bound if we can choose a second pair of
entries. In fact the bodies for that pair can be triangles.

\begin{proposition}\label{prop:triangles}
The fixed face of Theorem~\ref{thm:triples} can be enlarged,
preserving its original triple classification and all affirmative
marginals \(1/3\), so that two additional joint probabilities
multiplied by three give the three closed images
\[
  \operatorname{conv}\{(0,0),(1,0),(0,v_t)\},\qquad
  (v_q,v_{\qa},v_{\qc})=(d(K),2/3-d(K'),1-d(K)).
\]
For these triangles the area alone, or the perimeter alone, has
degree \(K,K',K\), respectively.
\end{proposition}
\begin{proof}
Before the conversion in Section~\ref{sec:face} adjoin a separate
copy of the polynomial system of Section~\ref{sec:three}. In
that copy fix \(\Theta=z_n I\) for the indicated triple, leaving
the first copy unrestricted. In the second copy add positive
contractions \(A,B\) satisfying
\[
           AY=YA,\qquad B\le (I-A)Y .
\]
The difference on the right can be required to be a positive
contraction by an extra variable. These are fixed rational
polynomial constraints. Read \(\tau(A),\tau(B)\) just as for
\(W_1,W_2\) in Section~\ref{sec:face}, using the same reference
question \(x_0\). That conversion preserves the equal marginals.
In the second copy the operator bounds of Section~\ref{sec:three}
give \(Y\le v_t I\). Thus \(\tau(B)\le v_t(1-\tau(A))\).

The two base vertices use \(B=0\) and \(A=0\) or \(I\).
For the top vertex take \(A=0,B=Y\). The finite solutions give
heights \(s_k\uparrow v_q\), and the two limiting solutions
have \(Y=v_t I\). Convexity now gives the asserted closed images.
A fixed finite solution of either system can be tensored into
any solution of the other, using matrix amplification and direct
sums. This leaves all the original readouts available in each
model. Finally the area is \(v_t/2\) and the perimeter is
\(1+v_t+\sqrt{1+v_t^2}\), both effectively invertible.
\end{proof}

\begin{center}
\begin{minipage}[c]{.38\linewidth}
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(146,105)(-27,-13)
\small
\put(0,0){\vector(1,0){114}}
\put(0,0){\vector(0,1){87}}
\put(0,-8){\makebox(0,0){\(0\)}}
\put(100,-8){\makebox(0,0){\(1\)}}
\put(-4,25){\makebox(0,0)[r]{\(1/4\)}}
\put(-4,50){\makebox(0,0)[r]{\(1/2\)}}
\put(-4,75){\makebox(0,0)[r]{\(3/4\)}}
\thicklines
\color{ink}\put(0,25){\line(4,-1){100}}
\put(30,9){\makebox(0,0){\(q\)}}
\color{sea}\put(0,50){\line(2,-1){100}}
\put(30,26){\makebox(0,0){\(\qa\)}}
\color{quiet}\put(0,75){\line(4,-3){100}}
\put(30,44){\makebox(0,0){\(\qc\)}}
\end{picture}
\end{minipage}\hfill
\begin{minipage}[c]{.57\linewidth}
\small
\textbf{Reading the height.} The same construction with the
rational triple \((1/4,1/2,3/4)\) illustrates the three closed
images in coordinates \((\tau(A),\tau(B))\). Each region
extends down to the common base. Their areas are \(1/8,1/4,3/8\).
For the digit triple in Proposition~\ref{prop:triangles},
the same factor of two recovers the respective coded real.
\end{minipage}
\end{center}

\subsection*{What a positive tolerance changes}

Keep the objective \(H=H_s\) for the strictly ordered triple in
Section~1. Write \(\mathcal C_q=C_q^s\) and \(\ell=L\), or
take all finite tensor correlations \(\mathcal C_q=C_q\) and
\(\ell=L^\sharp\) from Section~\ref{sec:face}. Define
\[
 f(e)=\sup_{\substack{p\in\mathcal C_q\\ \ell(p)\le e}}H(p),
 \qquad
 w(t)=\sup_{p\in\mathcal C_q}\{tH(p)-\ell(p)\}.
\]
In either convention, \(f(0)=\alpha\) and \(w(0)=0\).

\begin{corollary}\label{cor:slack}
In both conventions,
\[
       \lim_{e\downarrow0}f(e)=w'_+(0)=\beta>\alpha.
\]
Each sequence \(b_n=f(2^{-n})\) or \(b_n=2^n w(2^{-n})\)
decreases to \(\beta\) and is uniformly computable with \(K\).
Every function \(N\) with \(b_{N(j)}-\beta\le2^{-j}\)
satisfies \(K'\le_T K\oplus N\). A function with this property
can be computed with \(K'\).
\end{corollary}
\begin{proof}
For \(e>0\), allowing closure in \(f(e)\) leaves its value
unchanged. Mix a maximizing closure table with an arbitrarily
small positive weight on a finite zero-loss table. The mixture
has strict slack and so can be approximated by feasible finite
tables. Compactness now gives the first limit because the
zero-loss set in the closure is exactly \(F_{\qa}\). The quotient
\(w(t)/t\) for \(t>0\) is the penalized optimum with multiplier
\(1/t\), so the proof of~\eqref{eq:penalty} gives the second limit.

Both sequences are uniformly left-c.e.\ by finite-dimensional
real feasibility, using arbitrary states and effects in the
unrestricted case. Thus \(K\) computes their terms. The stated
bound on \(N\) then computes \(\beta\) from \(K\oplus N\).
Conversely \(K'\) computes \(\beta\) and can search in parallel
for terms with gap strictly below \(2^{-j}\).
\end{proof}

In particular even a halting oracle cannot supply a convergence
rate for this fixed experiment. In fact there is no computable sequence of rational estimates
with error tending to zero for either sequence, even arbitrarily
slowly. Such estimates would converge to \(\beta\), making it
computable with \(K\) by the Cauchy criterion. The oracle can
decide if any pair of terms beyond a proposed index violates
a rational tolerance. This argument does not identify a single
positive rational tolerance or coefficient with a noncomputable
optimum.

\subsection*{Reading the optima from two marginals}

\begin{corollary}\label{cor:marginals}
On a different fixed exposed face of a binary scenario, all
triples in Theorem~\ref{thm:triples} are realized by the same
family \(H_s\) with
\[
                 D_i(p)=3p(1\mid y_i),\qquad i=1,2,
\]
for two distinct questions. Here the marginals may vary on
the face.
\end{corollary}
\begin{proof}
Before the affine conversion in Section~\ref{sec:face}, adjoin
for each \(W_i\) a projection \(P_i\), a unitary \(U_i\) and a
positive contraction \(H_i\) satisfying
\[
                W_i-P_i=U_i^*H_iU_i-H_i .
\]
Taking traces gives \(\tau(P_i)=\tau(W_i)\), so the old upper
bounds apply. The issue is to retain the lower bounds even in
finite dimension.

For integers \(d\ge1\) and \(0\le r\le d\), put \(\rho=r/d\).
On a \(d\)-dimensional factor with indices \(0\le j<d\), set
\[
 f_j=j\rho-\lfloor j\rho\rfloor,\qquad
 p_j=\lfloor(j+1)\rho\rfloor-\lfloor j\rho\rfloor\in\{0,1\}.
\]
Take \(H=\operatorname{diag}(f_j)\), \(P=\operatorname{diag}(p_j)\)
and \(Ue_j=e_{j+1\bmod d}\). Then \(U^*HU-H=\rho I-P\)
since \(f_{j+1}-f_j=\rho-p_j\) and \(f_d=f_0=0\).

In the finite witnesses of Section~\ref{sec:three} we have
\(\Theta=z_n I\), \(Y=s_k I\), so both \(W_i=w_i I\) are
rational scalars. Amplify by a common denominator \(d\) and
use \(r_i=dw_i\) to satisfy both new equations exactly. On
the grids for \(Y=\beta I\) or \(\gamma I\), let \(d\) tend to
infinity and use \(r_i=\lfloor dw_i\rfloor\). The operator norm
errors are below \(1/d\) and vanish in the same ultraproduct
as the rotation errors.

Finally, in Lemma~\ref{lem:affine} represent each \(P=P_i\)
by the self-adjoint unitary letter \(u=2P-I\), imposing
\(u^2=1\) by a multiplication triangle. In the identified
first two corners the graph projections \(A=P_{12}(1)\) and
\(B=P_{12}(u)\) satisfy
\[
 AB=BA=\tfrac12\begin{pmatrix}P&P\\P&P\end{pmatrix},
\]
with zero third block. Add a partition of \(I\) into four
projections \(J_{ab}\) with \(A=J_{10}+J_{11}\) and
\(B=J_{01}+J_{11}\). These affine rows force \(J_{11}=AB\)
and the joint spectral projections supply the converse.
Take \(y_i\) to be the question for this \(J_{11}\).
Since each corner has trace \(1/3\), the normalized first-corner
trace gives \(3p(1\mid y_i)=\tau_1(P_i)=\tau_1(W_i)\).
Applying~\eqref{eq:faceloss} to all the enlarged rows exposes
the required fixed face.
\end{proof}

\paragraph{Scope and verification.}
The two-versus-three answer threshold concerns forced agreements.
The least number of questions is open in these constructions.
Corollary~\ref{cor:modulus} concerns agreement near a perfect
game score. Corollary~\ref{cor:slack} concerns optimizing over a
relaxed equality, where the limit itself has higher degree.

Ahmet Duman directed the research. OpenAI Codex developed much
of the mathematics, drafted the text and ran finite checks.
The checks concern finite examples. No independent human
proof review is claimed.

\end{document}